\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{amsmath,amsthm}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype}
\usepackage[textwidth=154mm,textheight=233mm,headheight=15pt,headsep=6mm,footskip=11mm]{geometry}
\usepackage{tikz,booktabs}
\usepackage{enumitem,needspace}
\usepackage{titlesec,fancyhdr}
\usepackage[font=small,labelfont=bf,labelsep=period,margin=4mm]{caption}
\usepackage{cite}
\definecolor{ink}{RGB}{22,54,79}
\definecolor{twist}{RGB}{0,93,112}
\definecolor{wall}{RGB}{156,61,21}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
  pdftitle={Transition sequences in a family of inhomogeneous T²-symmetric vacuum spacetimes},
  pdfauthor={DALIANG ZHAO AND CHAO LIU},
  pdfsubject={General relativity, cosmological singularities and dynamical systems},
  bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\titleformat{\section}{\large\bfseries}{\thesection.}{.55em}{}
\titleformat{\subsection}{\normalsize\bfseries}{\thesubsection.}{.5em}{}
\titlespacing*{\section}{0pt}{2.45ex plus .55ex minus .3ex}{1.1ex}
\titlespacing*{\subsection}{0pt}{2ex plus .35ex minus .2ex}{.7ex}
\setlist[enumerate]{leftmargin=*,label=\textup{(\roman*)},itemsep=.35ex,topsep=.6ex}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\mathrm d}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Ric}{\operatorname{Ric}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}

\newcommand{\err}{O_{\!*}}
\newcommand{\calQ}{\mathcal Q}
\newcommand{\calD}{\mathcal D}
\newcommand{\calB}{\mathcal B}
\newcommand{\smallhead}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\allowdisplaybreaks[1]
\begin{document}
\thispagestyle{plain}
\begin{center}
{\fontsize{18}{21}\selectfont\bfseries
Transition sequences in a family of inhomogeneous\\[3pt]
$T^2$-symmetric vacuum spacetimes\par}
\vspace{1.05em}
{\large DALIANG ZHAO AND CHAO LIU\par}
\end{center}
\begin{abstract}
We study sequences of isolated transitions near vanishing orbit area
in a family of inhomogeneous $T^2$-symmetric vacuum spacetimes on the
three-torus with nonzero twist. Each digit $n_i\in\{1,2\}$ counts wall
pulses between successive twist pulses. We require the pulses to approach
their isolated profiles and the intervening waits to tend to infinity in
logarithmic area time. Let $Q_s$ be the denominator of
$[0;n_0,\ldots,n_{s-1}]$, with $Q_0=1$. We prove that a word has such a
realization if and only if every alternating run of length $L$ starting at
$s$ satisfies $L\le C Q_s^2$ with one constant for the word. This order is
optimal. Every finite word occurs, and a single solution can have arbitrarily
long alternating runs, but no separated realization has an alternating
tail. The obstruction comes from a cumulative change in the relative
amplitudes of two competing modes. The generalized Kasner exponents have
no joint limit along any causal curve approaching zero orbit area.
\end{abstract}
\section{Introduction}\label{intro}

A Kasner transition law gives the outgoing velocity in terms of the incoming
one. Iterating the law produces a chain of candidate transitions. Even when
the velocity returns to its initial value, it remains to decide whether a
single solution of the Einstein equations can follow the chain indefinitely.
We study this question in an inhomogeneous vacuum family for which two modes
can grow at the same rate. The velocity then fails to determine which mode
reaches a prescribed threshold first.

The spacetimes have $\T^3$ Cauchy surfaces and a $\T^2$ action with nonzero
twist. We use the area density $R$ of the symmetry orbits as a clock,
with $y=-\log R$ increasing towards collapse. We consider chains with one
or two wall pulses between successive twist pulses. Recording these counts gives
a word $n_0n_1\cdots$ over $\{1,2\}$. Our question concerns
\emph{separated realizations}. In such a realization the pulses converge,
after aligning their rising threshold crossings, to the prescribed isolated
transitions, and the intervening waits tend to infinity in $y$.
Definition~\ref{def:separated} makes these requirements precise.

\smallhead{The selection rule}
Let $Q_s$ be the denominator of $[0;n_0,\ldots,n_{s-1}]$ in lowest terms,
with $Q_0=1$. A run of $L$ digits starting at $s$ is alternating if every
two consecutive digits in it differ. We prove that an infinite word has a
separated realization precisely when
\[
 \sup\left\{\frac{L}{Q_s^2}:\ n_s,\ldots,n_{s+L-1}
                    \ \text{is alternating}\right\}<\infty .
\]
Only digits \emph{before} the run enter the denominator. On every separated
realization, if $y_s$ is the rising twist at the start of the run, then
\[
 Q_s^2\asymp 1+\log\frac{R(y_0)}{R(y_s)}.
\]
The contraction accumulated before a run therefore sets the scale for its
length. A single realization has infinitely many runs of
length $2Q_s^2+1$ (Proposition~\ref{prop:words}). Every finite word extends to a realizable one, yet the
infinite word $1212\ldots$ cannot occur even as a tail. In fact two words
can have identical limiting frequencies for \emph{every} finite pattern
while only one has a separated realization.

The count has a geometric interpretation. For the given torus action,
the quotient metric and the norm of a Killing field determine the wall
pulses on an entire area slice. Along individual causal curves we find a
second manifestation of the oscillations. The unordered triple of generalized
Kasner exponents fails to converge along every such curve approaching $R=0$.
Two spacetime curvature invariants have independent differentials on a dense
open set. This excludes local spatial homogeneity on every open subset of
the collapsing region.

\subsection{Relation to previous work}

The description of oscillatory collapse by successive Kasner epochs
originates in the work of Belinskii, Khalatnikov and Lifshitz~\cite{BKL,BLK}
on the approach to cosmological singularities. The Kasner
solutions~\cite{Kasner} and the billiard description of transitions
\cite{DHN} give the local models for this picture. The digits in classical
Kasner coding count epochs in an era~\cite{BLK}. Here a digit counts walls
between two successive twists.

The passage from a chain of boundary orbits to a solution following that
chain has been studied in spatially homogeneous cosmology. Liebscher,
H\"arterich, Webster and Georgi~\cite{LHW} constructed solutions approaching
a periodic heteroclinic cycle. B\'eguin~\cite[Theorem~1.3]{Beguin}
treated points in closed forward-invariant aperiodic subsets of the Kasner
circle. Reiterer and Trubowitz~\cite{RT} used continued fractions to control
aperiodic sequences in vacuum Bianchi models. Liebscher, Rendall and
Tchapnda~\cite{LRT} studied cycles in the presence of a magnetic field.
For Bianchi type $\mathrm{VI}_{-1/9}$, Lappicy and Uggla~\cite{LU} obtained
explicit boundary transition maps and identified equal unstable eigenvalues
in the relevant network. We give the correspondence between the velocity
maps in Section~\ref{sec:problem}.

In the inhomogeneous setting, Berger and Moncrief~\cite{BM} constructed
$U(1)$-symmetric solutions using Mixmaster seeds. Berger, Isenberg and
Weaver~\cite{BIW} derived local bounce laws for $\T^2$-symmetric vacuum
spacetimes and investigated the interaction of twist and curvature terms
numerically. The relative strengths of growing modes enter the selection of
transitions also in the analysis of spike oscillations by Heinzle, Uggla
and Lim~\cite{HUL}. W.~Li~\cite{WLi} proved bounce results for Gowdy
spacetimes and posed the problem of describing data with infinitely many
bounces in $\T^2$ symmetry \cite[Conjecture~1.4]{WLi}.

We work with a circular ansatz in the norm and twist-potential variables
of the Ernst formulation~\cite{Ch90}. The circular-loop construction of
Moncrief is recorded in~\cite[Appendix~B.1]{Ch91}. For circular loops
in the ordinary Gowdy wave map, see Rendall~\cite{Rendall}. The choice
of variables matters for local homogeneity. Section~\ref{vac} reconstructs
the metric by quadratures, relates the dual variables to the
Gowdy-to-Ernst transformation~\cite{RW}, and verifies the vacuum equations
directly.

\subsection{The mechanism and the proof}

A twist sends a nonzero velocity $p$ to $4/p$. The subsequent walls each
reverse its sign and reduce its magnitude by two. On the periodic boundary
chain for $1212\ldots$, a pair $12$ restores the speed after five pulses
(Figure~\ref{fig}). At entry the competing amplitudes $\sqrt F$ and $w_+$
have equal linearized growth rates. At the midpoint of the stay preceding
each pair we measure the ratio $w_+/\sqrt F$ in the incoming orientation.
For $N$ consecutive pairs starting at $s$, suppose that $s,N\to\infty$
along one realization with $\log(1+y_s)=o(N)$. The ratio grows by a factor
\[
 \frac{3+c}{1+c}+o(1),\qquad c=2(\sqrt3-1),
\]
per pair, uniformly over the first $\lfloor\eta N\rfloor$ pairs for
any fixed $0<\eta<1/2$. The limiting factor is about $1.812$
(Corollary~\ref{cor:gain}). To prove necessity we
need a cumulative error bound even when the condition on $\log(1+y_s)$
fails.

Two estimates resolve this difficulty. First, the logarithms of the wall
amplitudes identify the waits that can be short relative to the local
time scale. These waits lie inside a twist--wall--twist sequence. Treating
all three pulses together by a perturbed open Toda system gives a summable
error in the twist integral (Section~\ref{size}). Second, two local
corrections to the logarithm of the amplitude ratio show that the three
pulses contribute only to the error. The remaining two walls give
the constant gain. On the
first $\lfloor\eta N\rfloor$ pairs, contraction of the continued
fraction compensates for the growing time over which we integrate
the errors (Section~\ref{loss}).

For the converse we start with the word. Two continued fractions measure
the separation of the wall amplitudes from the threshold at each prescribed
return (Section~\ref{linear}). The selection rule makes this separation
large enough to absorb the accumulated errors. We fix the initial
amplitudes and choose a single initial velocity by nested intervals
(Section~\ref{suff}). The geometric consequences are proved in
Sections~\ref{vac} and~\ref{osc}.
\section{The equations and the selection theorem}\label{sec:problem}

\subsection{The vacuum family}

Let $x,z^1,z^2$ be angles of period $2\pi$ on $\T^3$. The torus acts by
translations in $z^1,z^2$. Write $G$ for the Gram matrix of the two
Killing fields in an integral basis in which the twist vector is
$(0,k)^{\mathsf T}$, $k\ne0$. Put $R=\sqrt{\det G}$ and $y=-\log R$.
The area of a symmetry orbit is $4\pi^2 R$. In our family the squared
length of the first Killing field is
\[
 Y=G_{11}=(\cosh\rho-\sinh\rho\cos x)^{-1},
 \qquad \rho=\rho(y).
\]
Let $\mathcal N$ be the lapse for $y$ and let $\dd\ell$ be arclength on
the quotient circle of a slice. The four variables used below are
\begin{equation}\label{read}
 p=\rho',\quad F=1+q'/q,\quad w_\pm=\tfrac12 q e^{\pm\rho},
 \qquad
 q^{-1}=\frac1{2\pi}\int_{\mathbb S^1}\mathcal N^{-1}\,\dd\ell .
\end{equation}
Primes denote $\dd/\dd y$. We call $F$ the twist amplitude and $w_\pm$
the wall amplitudes. The evolution equations are
\begin{equation}\label{ode}
 \begin{aligned}
 p'&=Fp-w_+^2+w_-^2, & w_\pm'&=(F-1\pm p)w_\pm,\\
 F'&=F(2+F-E/2), & E&=p^2+(w_+-w_-)^2 .
 \end{aligned}
\end{equation}
We specify the family by constructing a vacuum metric from each bounded
positive orbit of \eqref{ode} in Section~\ref{vac}. There we obtain
$F=k^2Y\mathcal N^2/(2R^4)$. Thus the twist constant can be fixed while
the amplitude varies.

Here positivity refers to $F,w_+,w_-$, with no restriction on $p$.
The polynomial vector field gives local existence, uniqueness and
continuous dependence~\cite{ODE}. Integrating each logarithmic rate
shows that positivity persists on compact solution intervals.
A bounded solution extends past any finite endpoint since its derivative
is bounded and the limiting state supplies new initial data.

The variable $E$ has both a geometric and a dynamical interpretation.
Writing $\,{}^{(3)}\mathcal R$ for the scalar curvature of an area slice,
we have
\begin{equation}\label{energy}
 E=\max_x\bigl(-2\mathcal N^2\,{}^{(3)}\mathcal R\bigr),\qquad
 E'=2FE-2(w_+-w_-)^2 .
\end{equation}
The first identity follows from \eqref{profile}. For the second, use
$(w_+-w_-)'=(F-1)(w_+-w_-)+p(w_++w_-)$ in the derivative of $E$.
Thus the two terms driving the change in the peak curvature have opposite
signs.

\subsection{Isolated pulses and their order}

The line $F=w_+=w_-=0$ consists of equilibria. A connecting orbit
on which just one amplitude is positive defines an isolated pulse.
Direct differentiation in \eqref{ode} gives the first integrals
\begin{equation}\label{integrals}
 K_F=\frac{2+F+p^2/2}{p}\quad\text{on a twist with }p\ne0,
 \qquad
 K_s=(p-s)^2+w_s^2\quad\text{on a wall }s=\pm1.
\end{equation}
On a twist $p'=Fp$ and $F=pK_F-2-p^2/2$. On a wall $sp'=-w_s^2$
and $w_s^2=K_s-(p-s)^2$. In each case the velocity moves monotonically
between the two roots of the corresponding quadratic and the active
amplitude has just one maximum. The incoming and outgoing equilibrium
velocities are related by
\begin{equation}\label{rules}
 p_{\rm out}=\frac4{p_{\rm in}}\quad(0<|p_{\rm in}|<2),
 \qquad
 p_{\rm out}=2s-p_{\rm in}\quad(sp_{\rm in}>1),
\end{equation}
respectively.

\smallhead{Relation to local bounce laws}
For one wall put $t=e^{-y}$ and $(\mathcal P,\mathcal Q)=(sp,w_s)$.
Then $t\partial_t\mathcal P=\mathcal Q^2$ and
$t\partial_t\mathcal Q=(1-\mathcal P)\mathcal Q$. This is the planar
system of W.~Li~\cite[Eq.~(1.19)]{WLi}, with circular first integral $K_s$.

On a positive orbit in fixed labels $Y=e^{-s\rho}$ at $\cos x=-s$.
In the variables of Berger, Isenberg and Weaver~\cite[Eqs.~(3), (14)
and (50)]{BIW}, the velocity there is
$w_{\rm BIW}=1+(\log Y)'=1-sp$. Substituting the boundary values of $p$
in this expression, we obtain the twist and kinetic entries in
\cite[Table~III]{BIW},
\[
 w_{\rm BIW}\longmapsto\frac{w_{\rm BIW}+3}{w_{\rm BIW}-1},
 \qquad w_{\rm BIW}\longmapsto-w_{\rm BIW}.
\]
At $\cos x=s$ the same wall sends $1+sp$ to $1+s(2s-p)=3-sp$,
giving the curvature law $w_{\rm BIW}\mapsto4-w_{\rm BIW}$.
Our count uses both extrema of $Y$ over the slice.

In the extended Kasner parameter $\check u=-p/2$, the twist and positive
wall maps become $\check u\mapsto1/\check u$ and
$\check u\mapsto-1-\check u$. For $-1<\check u<-1/2$ their
twist--wall--twist composition is $-\check u/(1+\check u)$.
These are also the boundary velocity maps of the single and double
frame transitions in Lappicy and Uggla~\cite[Eqs.~(62)--(63) of the preprint]{LU}.

\smallhead{The reference chain}
A block consists of a twist followed by $n=1$ or $2$ walls.
We require an entrance speed greater than two at each wall.
Using the symmetry $(p,w_+,w_-)\mapsto(-p,w_-,w_+)$, orient the block
so that the incoming velocity is positive. Each wall then reverses the
sign of the velocity and reduces its magnitude by two. If $t$ is the
speed at the end of the block, the speed at the entrance must be
$U_n(t)=4/(2n+t)$. Set
\[
 b=\sqrt3-1,\qquad c=2b,\qquad I=[b,c].
\]
Both $U_1$ and $U_2$ map $I$ into itself, with $U_1(b)=c$, $U_2(c)=b$
and $|U_n'|\le 4/(2+b)^2<1$. For any infinite word $(n_i)_{i\ge0}$
the intervals $U_{n_i}\circ\cdots\circ U_{n_{i+m}}(I)$ are nested
and their diameters tend to zero. Their intersection defines the unique
sequence of speeds $a_i\in I$ satisfying
\begin{equation}\label{tail}
 a_i=U_{n_i}(a_{i+1}),\qquad a_{i+1}=4/a_i-2n_i .
\end{equation}
Write $T_n(a)=4/a-2n$ for the forward speed map. In block $i$ the signed velocity after the twist and $j$ walls is
\[
 p_j=(-1)^j\bigl(2(n_i-j)+a_{i+1}\bigr),\qquad 0\le j\le n_i .
\]
In this orientation the first wall is $w_+$ and the second, if present,
is $w_-$. After a one-wall block we reflect $p$ and interchange the
wall labels for the next block. In fixed physical labels the walls
always alternate in sign. The digits record how many of them occur
between twists. Figure~\ref{fig} illustrates the pair $12$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.88cm,y=.82cm,font=\small]
 \pgfmathsetmacro{\bn}{sqrt(3)-1}
 \pgfmathsetmacro{\cn}{2*\bn}
 \foreach \e in {0.5,1,2,4,8,16,32}{
   \draw[black!14,line width=.35pt] (0,{1+ln(\e)})--(5,{1+ln(\e)});
   \node[left,inner sep=2pt] at (0,{1+ln(\e)}) {$\e$};}
 \foreach \x in {1,3,4}{\draw[black!40,densely dotted] (\x,0)--(\x,4.68);}
 \draw[black!55] (2,0)--(2,5.23);
 \draw[black!80] (0,4.68)--(0,0)--(5,0);
 \draw[black!50,densely dashed] (0,{1+ln(\cn*\cn)})--(5,{1+ln(\cn*\cn)});
 \node at (-.41,4.61) {$E$};
 \foreach \i/\a/\b in {0/\cn/{2+\bn},2/\bn/{4+\cn}}{
  \draw[twist,line width=1.4pt] plot[domain=0:1,samples=41,variable=\t]
   ({\i+\t},{1+2*ln((\a)+((\b)-(\a))*(1-cos(180*\t))/2)});
  \node[twist] at ({\i+.5},4.99) {$F$};}
 \foreach \i/\a/\b/\lab in {1/{2+\bn}/\bn/+,3/{4+\cn}/{2+\cn}/-,4/{2+\cn}/\cn/+}{
  \draw[wall,line width=1.25pt,dash pattern=on 3pt off 1.1pt] plot[domain=0:1,samples=51,variable=\t]
   ({\i+\t},{1+ln((\a)^2+((\b)^2-(\a)^2)*(1-cos(180*\t))/2)});
  \node[wall] at ({\i+.5},4.99) {$w_{\lab}$};}
 \foreach \i/\a in {0/\cn,1/{2+\bn},2/\bn,3/{4+\cn},4/{2+\cn},5/\cn}
   \fill[ink] (\i,{1+2*ln(\a)}) circle[radius=1.65pt];
 \foreach \l/\r/\n in {0/2/1,2/5/2}{
   \draw[ink] ({\l+.04},5.32)--({\l+.04},5.47)--({\r-.04},5.47)--({\r-.04},5.32);
   \node[ink] at ({(\l+\r)/2},5.82) {$n=\n$};}
 \node[below,inner sep=2pt] at (2.5,0) {Successive isolated transitions};
\end{tikzpicture}
\caption{One pair $12$ on the periodic boundary chain, in fixed wall
labels. The quantity $E$ in \eqref{energy} rises on twists and falls on
walls. It returns to $c^2$ (horizontal dashed line) after five pulses.
The dots mark equilibrium values on a logarithmic scale. Each pulse is
parametrized separately by interpolating the signed velocity between its
endpoints with weight $(1-\cos\pi t)/2$, $0\le t\le1$.}
\label{fig}
\end{figure}

\subsection{Passages and stays}

Fix $0<\eps\le10^{-3}$. On a reference twist $F$ attains
$(4/a_i-a_i)^2/8$, and on a reference wall the maximum of $w_s$ is
$|p_{\rm in}-s|$ for a wall. Both are uniformly greater than $\eps$.
The closed portion between the rising and falling crossings of $\eps$
is the reference passage. Both crossings are transverse, and the
crossing velocities differ from the adjacent equilibrium velocities by
$O(\eps)$ uniformly by \eqref{integrals}. For fixed $\eps$ the durations
are uniformly bounded by continuity on the compact speed ranges.
Number these passages by $m=0,1,\ldots$ and write their profiles in
fixed labels as $\bar X_m:[0,\bar d_m]\to\R^4$.

\Needspace{15\baselineskip}
\begin{definition}[Separated realization]\label{def:separated}
A separated realization of $(n_i)_{i\ge0}$ is a bounded solution
$X=(p,F,w_+,w_-)$ of \eqref{ode} on $[0,\infty)$ with $F,w_+,w_->0$.
For one choice of the initial orientation there must be times
$0=t_0<t_0^{\downarrow}\le t_1<t_1^{\downarrow}\le\cdots$ with the following properties.
\begin{enumerate}
\item On $[t_m,t_m^{\downarrow}]$ the amplitude prescribed by passage $m$ crosses
$\eps$ transversely upward at $t_m$ and downward at $t_m^{\downarrow}$, and is
strictly greater than $\eps$ in between. The other two amplitudes are
at most $\eps$ throughout the closed passage.
\item With $d_m=t_m^{\downarrow}-t_m$, in fixed physical labels,
\[
 |d_m-\bar d_m|+
 \sup_{0\le t\le\min(d_m,\bar d_m)}
 \|X(t_m+t)-\bar X_m(t)\|\longrightarrow0
 \qquad(m\to\infty).
\]
\item On each closed stay $[t_m^{\downarrow},t_{m+1}]$, possibly a singleton,
all amplitudes are at most $\eps$ and $p$ is within $1/20$ of the
prescribed signed equilibrium velocity. The lengths $t_{m+1}-t_m^{\downarrow}$
tend to infinity.
\end{enumerate}
\end{definition}

On a stay the three logarithmic rates in \eqref{ode} have fixed signs
and moduli at least $\mu=1/25$. Indeed,
$U_1(I)\subset[1.1,1.5]$, $U_2(I)\subset[0.7,0.9]$, and wall entrance
speeds belong to $[2.7,5.5]$. Allowing $1/20$ on either side gives
$|F-1\pm p|\ge0.05-\eps$. For $|p|\le1.55$ the twist rate is at least
$2-(1.55^2+\eps^2)/2$, and for $|p|\ge2.65$ it is at most
$2+\eps-2.65^2/2$. In the incoming orientation, $w_+$ grows along
with the twist precisely when the next block has one wall.

\subsection{The main theorems}

Equation~\eqref{tail} gives $a_i/2=(n_i+a_{i+1}/2)^{-1}$.
For $s\ge1$ let $Q_s$ be the denominator of $[0;n_0,\ldots,n_{s-1}]$
in lowest terms. The convergent recurrence~\cite{DLMF} is
\begin{equation}\label{den}
 Q_{-1}=0,\qquad Q_0=1,\qquad Q_{i+1}=n_iQ_i+Q_{i-1}.
\end{equation}
Indeed, the product of the matrices $\bigl(\begin{smallmatrix}0&1\\1&n_i\end{smallmatrix}\bigr)$
in increasing order of $i$ from $0$ to $s-1$ has bottom row
$(Q_{s-1},Q_s)$. Acting by fractional linear transformations on zero
gives the stated continued fraction, and determinant $(-1)^s$ implies
coprimality of the last column. A finite string $n_s,\ldots,n_{s+L-1}$
is alternating if adjacent digits differ. We include nonmaximal runs. We write $A\lesssim B$ if $A\le C B$
for a constant independent of the running indices, and $A\asymp B$
if both $A\lesssim B$ and $B\lesssim A$.

\Needspace{6\baselineskip}
\begin{theorem}[Selection of wall counts]\label{main}
Fix $0<\eps\le10^{-3}$. A word in $\{1,2\}^{\mathbb N_0}$ has a
separated realization if and only if there is a constant $C<\infty$
such that every finite alternating run of length $L$ starting at $s$
satisfies
\begin{equation}\label{crit}
 L\le C Q_s^2 .
\end{equation}
\end{theorem}

The same $C$ must work for all starting indices and lengths in a given
word. Sections~\ref{linear} and~\ref{suff} construct a realization.
Sections~\ref{size} and~\ref{loss} prove necessity.
Proposition~\ref{prop:time} identifies the scale $Q_s^2$ with the elapsed
logarithmic area time up to uniform multiplicative constants and an
additive normalization at the first twist.

Let $g_y$ be the induced metric on a slice and
$K=\tfrac12\mathcal L_n g_y$ its second fundamental form for the unit
normal $n$ towards collapse. The generalized Kasner exponents are the
eigenvalues of $P^i{}_j=K^i{}_j/\tr K$~\cite{R97,BIW}.

\Needspace{12\baselineskip}
\begin{theorem}[Vacuum spacetimes]\label{geometric}
For every separated realization and every real $k\ne0$ there is a
smooth $\T^2$-symmetric vacuum metric on $(-\delta,\infty)\times\T^3$
for some $\delta>0$, with twist vector $(0,k)^{\mathsf T}$ and Cauchy
slices of orbit area density $R=e^{-y}$. On $y\ge0$ it has the following
properties.
\begin{enumerate}
\item The metric and the torus action recover the word. If $y_i$ are
the successive rising crossings of $F=\eps$, starting at $y_0=0$,
then $n_i$ is the number of connected components of
\begin{equation}\label{wallcount}
 \{y_i<y<y_{i+1}: q(y)\max_xY(y,x)>2\eps\}.
\end{equation}
\item The scalar curvature of the slices is strictly negative away
from $x=0,\pi$ and vanishes on those two tori. As $R\to0$,
$|\tr K|\to\infty$ uniformly. The remaining proper time on any
timelike curve approaching $R=0$ is $O(R^{3/2})$.
\item Along every time-oriented, locally absolutely continuous causal curve approaching
$R=0$, the triple of generalized Kasner exponents arranged in nondecreasing
order has no limit.
\item No nonempty open subset of $y>0$ is locally spatially homogeneous.
\end{enumerate}
\end{theorem}

Local spatial homogeneity means that a local group of spacetime
isometries acts transitively on three-dimensional spacelike leaves.
The proof occupies Sections~\ref{vac} and~\ref{osc}. In particular,
the count in \eqref{wallcount} uses the whole quotient circle, whereas
the failure of convergence in (iii) holds along each individual curve.

\subsection{Finite words and the optimal order of the bound}

\begin{corollary}\label{cor:finite}
Every finite word occurs as an initial string of a separated realization.
No separated realization has an alternating tail.
\end{corollary}
\begin{proof}
Repeat the final digit of a nonempty word of length $m$ forever.
Every alternating run has length at most $m$, and $Q_s\ge1$.
Conversely, an alternating tail would give arbitrarily large $L$
at one fixed $s$ in \eqref{crit}.
\end{proof}

\begin{proposition}\label{prop:words}
There are two infinite words with identical limiting frequencies for
every finite pattern, exactly one of which has a separated realization.
In the realizable word infinitely many maximal alternating runs have
length $2Q_s^2+1$ at their respective starting indices $s$.
\end{proposition}

\begin{proof}
Starting with $s_1=0$, concatenate strings $(12)^{d_j}1$ and set
$s_{j+1}=s_j+2d_j+1$. Choose $d_j=Q_{s_j}^2$ in the first word and
$d_j=jQ_{s_j}^2$ in the second, each time computing $Q_{s_j}$ from the
digits already written. Each join is $11$, so the displayed strings
are exactly the maximal alternating runs. In the first word any subrun
starting at $s\ge s_j$ inside string $j$ has length at most
$2Q_{s_j}^2+1\le3Q_s^2$ by \eqref{den}. In the second word the ratios
of lengths to $Q_{s_j}^2$ are unbounded. Apply Theorem~\ref{main}.

In both words the lengths tend to infinity. The number $J(m)$ of joins
in the first $m$ digits is $o(m)$, since for every $D>0$ all sufficiently
late strings have length at least $D$ and $J(m)\le O_D(1)+m/D$.
At most $(r-1)J(m)$ windows of a fixed length $r$ cross a join.
Within each remaining string or final fragment, the counts of the two
alternating patterns of length $r$ differ by at most one. Their total
difference is at most $J(m)+1$ among windows avoiding joins. Dividing
by $m-r+1$ gives frequency $1/2$ for each alternating pattern and zero
for all others.
\end{proof}

Since $Q_s\to\infty$, the first word rules out replacing $Q_s^2$ by
$Q_s^\alpha$ with $\alpha<2$ even if the constant may depend on the
realization.
\section{Transport of the wall amplitudes}\label{linear}

The incoming speed fixes the order of the transitions in the boundary
chain. For a positive solution, the order also depends on the sizes of
the two walls. At a rising twist we record their logarithms in the
incoming orientation. We use the variables
\[
 u=-\log w_+,\qquad v=-\log w_-,\qquad f=-\log F,\qquad
 h=\frac{u+v}{2},\qquad z=\frac{v-u}{2}.
\]
In fixed physical labels these variables satisfy $h=\log(2/q)$ and
$z=\rho$ in the geometric notation of \eqref{geom:change}. We call
$u$ and $v$ the wall deficits. A change of orientation interchanges the
deficits and sends $z$ to $-z$. Between changes of orientation,
\eqref{ode} gives the exact rates
\[
 h'=1-F,\qquad z'=p,\qquad
 f'=\frac{p^2}{2}-2-F+\frac{(w_+-w_-)^2}{2}.
\]

The velocity on the section $F=\eps$ differs from the adjacent
equilibrium velocity even on the boundary. To account for this offset,
we parametrize the section by the incoming equilibrium speed $\sigma$
of the isolated twist through $(p,F)$. By \eqref{integrals},
\[
 \sigma+\frac4{\sigma}=2K_F
        =p+\frac{4+2\eps}{p}.
\]
We take the smaller positive root for $\sigma$ and, conversely, the
smaller positive root for $p$ given $\sigma$. Both roots are uniformly
simple for $\sigma$ near $I$ and $0<\eps\le10^{-3}$, since
$4/\sigma-\sigma$ is bounded away from zero there. On this branch
$p=\sigma+O(\eps)$ and $F'>0$ when the walls are sufficiently small.

\subsection{The ideal return}

We first compute a linear map on $(h,z)$ for each fixed incoming
speed. Logarithmic coordinates also occur in the analysis of type-Z
cycles by Podvigina~\cite{Pod} and linearized passages are combined
in a Bianchi $\mathrm{VI}^{*}_{-1/9}$ network by Buchner~\cite{Buch}.
Following the piecewise linear approximation in
\cite[Section~3]{KLKSS}, we place the instantaneous transitions at
zero deficit of the active amplitude. At a transition only the velocity
changes, according to the isolated law. During a stay we hold $p$
constant and use the rates
\[
 (h',z',f')=(1,p,p^2/2-2).
\]
The ideal calculation ends at $f=0$ after the prescribed walls, even
if another wall would have arrived earlier. The order of crossings
for the actual solution will be proved in Section~\ref{suff}.

\begin{lemma}\label{lem:ideal-transport}
Let $n\in\{1,2\}$ and let $\sigma$ be sufficiently close to $U_n(I)$.
Write $r=4/\sigma$ and $t=T_n(\sigma)=r-2n$. In the incoming
orientation of the next block, the ideal return
$M_n(\sigma)(h,z)=(\widehat h,\widehat z)$ is given by
\begin{equation}\label{ideal}
 \widehat h=h+\frac{4n(nh-z)}{4-t^2},\qquad
 \widehat z=z-rh+t\widehat h .
\end{equation}
\end{lemma}

\begin{proof}
The frozen rates preserve the two linear forms
\[
 \calB=ph-z,\qquad \calD=(4+p^2)h-2pz+2f.
\]
At a wall of sign $s$ we have $z=sh$. Thus
$\calB=(p-s)h$ and $\calD=(3+(p-s)^2)h+2f$ there. The reflection
$p\mapsto 2s-p$ reverses $\calB$ and preserves $\calD$. Reorienting
after an odd number of walls cancels the sign change in $\calB$.
Since $f=0$ at both twists, comparison just after the initial twist
and just before the next one gives
\begin{align*}
 t\widehat h-\widehat z&=rh-z,\\
 (4+t^2)\widehat h-2t\widehat z&=(4+r^2)h-2rz.
\end{align*}
Eliminating $\widehat z$ yields
$(4-t^2)(\widehat h-h)=(r-t)^2h-2(r-t)z$.
Now $r-t=2n$ and $t$ is close to $I\subset(0,2)$.
\end{proof}

\subsection{Coordinates determined by the two tails}

The speed $a_i$ depends only on the digits from $i$ onward. To record
the preceding digits, extend the word by $n_j=n_0$ for $j<0$ and set
\[
 l_i=\lim_{m\to\infty}
       U_{n_{i-1}}\circ\cdots\circ U_{n_{i-m}}(b).
\]
The images of $I$ under the displayed compositions are nested and their
diameters tend to zero by uniform contraction. In particular
$l_{i+1}=U_{n_i}(l_i)$. In the unit square the two coordinates
$x_+=a_i/2$ and $x_-=l_i/2$ evolve by
\[
 (x_+,x_-)\longmapsto
 \left(\frac1{x_+}-n_i,\frac1{n_i+x_-}\right),\qquad
 n_i=\left\lfloor\frac1{x_+}\right\rfloor .
\]
This is the continued-fraction map of \cite[Eq.~(4.5)]{KLKSS}
and \cite[Eq.~(6.12)]{DL}. See also Chernoff and Barrow~\cite{CB}
for a two-sided shift in Mixmaster dynamics. The two tails determine
an initial amplitude parameter in \cite[Eq.~(4.4)]{KLKSS}.

Here the quantities associated with the scale and the imbalance of
the walls are
\[
 A_i=\prod_{j=0}^{i-1}\frac4{a_j^2},\qquad
 r_i=\frac{a_i-l_i}{1-a_i l_i/4},\qquad A_0=1 .
\]
The indexed ratio $r_i$ is distinct from the twist exit speed $r$ in
Lemma~\ref{lem:ideal-transport}. A related scale occurs in
\cite[Proposition~4.4 and Theorem~6.2]{RT}. With $k_{\nu+1}=n_\nu$
in that notation, $w_{J(\nu)}=x_\nu=[0;n_\nu,n_{\nu+1},\ldots]$,
so the product over $i$ eras is
$\prod_{\nu=0}^{i-1}x_\nu x_{\nu-1}=(x_{-1}/x_{i-1})A_i^{-1}$.
Section~\ref{size} will relate $A_i$ to the actual wall deficits.

The identity $2/a_j=n_j+a_{j+1}/2$ and \eqref{den} give
\[
 \frac{2}{a_j}\left(Q_j+Q_{j-1}\frac{a_j}{2}\right)
   =Q_{j+1}+Q_j\frac{a_{j+1}}{2}.
\]
Iterating from $Q_0=1$, $Q_{-1}=0$ and using $Q_{i-1}\le Q_i$, we obtain
\begin{equation}\label{scale}
 \sqrt{A_i}=Q_i+Q_{i-1}a_i/2,\qquad
 Q_i^2\le A_i\le4Q_i^2 .
\end{equation}
In particular $1<4/c^2\le A_{i+1}/A_i\le4/b^2$.

At index $i$ write $a=a_i$, $l=l_i$ and introduce the linear forms
\begin{equation}\label{rows}
 \begin{aligned}
 S&=(4+a^2)h-2az,\qquad T=ah-z,\\
 W&=T-\frac{lS}{4+al}=\frac{4-al}{4+al}(r_i h-z).
 \end{aligned}
\end{equation}

\begin{lemma}\label{lem:transport-rows}
The change of coordinates $(h,z)\mapsto(S,W)$ and its inverse are
uniformly bounded. For $|z|\le h$ one has $S\asymp h$. If the output
coordinates are evaluated at index $i+1$, the ideal return
$M_{n_i}(a_i)$ acts by
\begin{equation}\label{diagonal}
 S^+=4S/a^2,\qquad W^+=-W .
\end{equation}
\end{lemma}

\begin{proof}
The determinant is $a^2-4$, uniformly separated from zero on $I$.
For $|z|\le h$ the bounds on $S$ follow from
$4+a^2-2a=3+(a-1)^2$ and boundedness of $a$. At the outgoing
speed $4/a$ of the initial twist, $\calD=4S/a^2$ and
$\calB=S/a-T$. These are precisely $S^+$ and $T^+$ by the proof
of Lemma~\ref{lem:ideal-transport}, since $T_{n_i}(a)=a_{i+1}$.
The two recursions for the tails imply
\[
 \frac{l_{i+1}}{4+a_{i+1}l_{i+1}}
   =\frac{1}{2n_i+l+a_{i+1}}=\frac{a}{4+al}.
\]
Consequently $W^+=S/a-T-4S/[a(4+al)]=-W$.
\end{proof}

\subsection{The smaller deficit at a cut}

On the line $W=0$ the smaller deficit is $h(1-|r_i|)$. Uniform
growth of $S$ alone therefore gives little information when $|r_i|$
is close to one. We quantify this loss by looking at both sides of
the cut between $n_{i-1}$ and $n_i$.

\begin{lemma}\label{margin}
Let $m_i$ be the largest integer $m\ge0$ such that the $2m$ digits
from $i-m$ through $i+m-1$ alternate, allowing the empty string. Then
\begin{equation}\label{cut}
 A_i(1-|r_i|)\asymp A_{i-m_i}.
\end{equation}
The comparison constants are absolute. Under \eqref{crit} there
exists $\kappa>0$ depending only on the constant in that condition
such that $A_i(1-|r_i|)\ge\kappa(i+1)$ for all $i\ge0$.
\end{lemma}

\begin{proof}
Since $n_{-1}=n_0$, we have $m_i\le i$. On $I^2$ the function
$R(a,l)=(a-l)/(1-al/4)$ has partial derivatives
\[
 \partial_a R=\frac{1-l^2/4}{(1-al/4)^2},\qquad
 \partial_l R=-\frac{1-a^2/4}{(1-al/4)^2}.
\]
Their moduli are bounded above and below by positive constants.
Since $R(c,b)=1$ and $R(b,c)=-1$, integration along coordinate
segments compares $1-|R|$ with the distance to the nearer of these
two corners.

Set $q_*=2-\sqrt3$ and
\[
 B(x)=\frac{x-b}{x+1+\sqrt3},\qquad
 C(x)=\frac{c-x}{x+2+2\sqrt3}.
\]
Direct substitution gives
$C(U_1x)=q_*B(x)$ and $B(U_2x)=q_*C(x)$.
The digits of $c$ and $b$ are respectively $1212\ldots$ and
$2121\ldots$. If a tail matches one endpoint for exactly $d$ digits,
iterating the two identities gives distance comparable to $q_*^d$.
Indeed $B$ and $C$ are comparable to distance from their respective
zeros on $I$, and at the first mismatch the wrong branch has image
a fixed positive distance from the required endpoint. An infinite
match gives distance zero.

Read $a_i$ to the right and $l_i$ to the left of the cut. For at
least one corner both tails match for at least $m_i$ digits. For
each corner at least one match has length at most $m_i$, since two
longer matches would extend the alternating string on both sides.
It follows that $1-|r_i|\asymp q_*^{m_i}$, including the case of an
infinite match on one side.

For $m=m_i$ let $V=U_{n_{i-m}}\circ\cdots\circ U_{n_{i-1}}$, with
the empty composition equal to the identity. The chain rule gives
\[
 |V'(a_i)|=\prod_{j=i-m}^{i-1}\frac{a_j^2}{4}
       =\frac{A_{i-m}}{A_i}.
\]
For $m>0$ the alternating digits give $D_1\circ V=q_*^m D_2$ for
some $D_1,D_2\in\{B,C\}$. Both derivatives have modulus bounded
above and away from zero on $I$. Differentiation thus gives
$|V'(a_i)|\asymp q_*^m$, also valid for $m=0$. This proves \eqref{cut}.

Finally $i-m\ge0$, so for $m>0$ the string under consideration lies
in the original word. By \eqref{crit} and \eqref{scale},
$2m\le C Q_{i-m}^2\le C A_{i-m}$. This inequality is automatic
for $m=0$. Geometric growth gives $i-m+1=O(A_{i-m})$, and addition
proves the lower bound.
\end{proof}
\section{Construction of a separated realization}\label{suff}

Fix a word satisfying \eqref{crit} and fix $0<\eps\le10^{-3}$. We
construct the orbit by varying a single initial velocity. As in the
local and global maps for Bianchi chains~\cite{LHW,LRT}, we treat
stays and passages separately. The main issue occurs after the last
wall of a block. A second wall can grow during the recovery of the
twist, and we must decide which amplitude reaches $\eps$ first.

Set $F(0)=\eps$ and prescribe $S_0=K$, $W_0=0$, where $K$ is a large
constant. By \eqref{rows} these data determine both initial walls.
We vary $\sigma_0$ and use the section parametrization of
Section~\ref{linear} to recover $p(0)$. At successive rising twist
sections we seek
\begin{equation}\label{eq:speed-targets}
 \sigma_i\in I_i=[a_i-\delta_i,a_i+\delta_i],\qquad
 \delta_i=(K A_i)^{-1}.
\end{equation}
In each block we first prove the existence of the entire return
for every initial parameter retained so far. We then restrict the
initial parameter to meet the next target.

\subsection{The deficits available for one return}

Write $X_i=(h_i,z_i)$ for the data at the $i$th rising twist,
in its incoming orientation. All norms on these pairs below are
maximum norms. The constants may depend on $\eps$ and on the bound
in \eqref{crit}. We make explicit their independence of the bound
$B_0$ used to control earlier returns.

\begin{lemma}\label{lem:deficit-room}
Suppose the orbit has reached section $i$, has met
\eqref{eq:speed-targets} through $i$, and satisfies
\[
 \|X_{j+1}-M_{n_j}(a_j)X_j\|_\infty\le B_0
 \qquad (0\le j<i).
\]
There are constants $C_0,C,\eta>0$, independent of $B_0\ge0$, $K$
and $i$, with the following property. If $K\ge C_0(1+B_0)$, both
deficits of $X_i$ and both deficits of $M_{n_i}(\sigma)X_i$ for
any $\sigma\in I_i$ belong to
\begin{equation}\label{room}
 [m,CH],\qquad m=\eta K(i+1),\qquad H=K A_i .
\end{equation}
\end{lemma}

\begin{proof}
Applying the rows at index $j+1$ to each error gives
$S_{j+1}=(A_{j+1}/A_j)S_j+O(B_0)$ and
$W_{j+1}=-W_j+O(B_0)$ by \eqref{diagonal}. Hence
\begin{equation}\label{iteration}
 S_i=A_i\bigl(K+O(B_0)\bigr),\qquad W_i=O(iB_0),
\end{equation}
since $\sum_{j\ge0}A_{j+1}^{-1}<\infty$. The same bounds with
$i$ replaced by $i+1$ hold for the predicted output at $a_i$, by
including one further step with zero error.

At index $j=i$ or $i+1$, setting $W=0$ while keeping $S$ fixed
gives $h=S/(4+a_j^2-2a_jr_j)$ and $z=r_jh$. The denominator is
uniformly positive and bounded, since $|r_j|\le1$. Restoring $W$
changes each deficit by at most $C|W|$ by Lemma~\ref{lem:transport-rows}.
For $K$ sufficiently large compared with $B_0$, the smaller deficit
is therefore at least
\[
 c_0 K A_j(1-|r_j|)-CjB_0
 \ \ge\ c_0\kappa K(j+1)-CjB_0
\]
by Lemma~\ref{margin}. Taking $C_0$ large absorbs the last term.
Both deficits are $O(KA_j)=O(H)$ by \eqref{iteration} and the
bounded ratio $A_{i+1}/A_i$. Finally the coefficients of
$M_{n_i}(\sigma)$ in \eqref{ideal} have uniformly bounded first
derivatives near $U_{n_i}(I)$. Replacing $a_i$ by $\sigma$ changes
the predicted deficits by at most $CH\delta_i=C$. Decreasing $\eta$
and increasing $C_0,C$ proves \eqref{room}.
\end{proof}

\subsection{The predicted durations and the required accuracy}

Work in block $i$ with $n=n_i$, $\sigma=\sigma_i\in I_i$,
$r=4/\sigma$, $t=r-2n$ and $(u,v)=(u_i,v_i)$. We call the
isolated passages for $\sigma$ the trial passages. The prescribed
passages are those for $a_i$. For $K$ large,
\[
 3/5\le t\le8/5,\qquad
 13/5\le r-2j\le29/5\quad(0\le j<n).
\]
In the ideal calculation the durations before the first and second
walls are
\[
 d_1=\frac{u}{r-1},\qquad
 d_2=
 \begin{cases}
  0 & (n=1),\\
  \bigl(v+(r+1)d_1\bigr)/(r-3)&(n=2).
 \end{cases}
\]
Indeed the second deficit has rate $1+r$ up to the first wall and
rate $3-r$ after it in the original orientation. For $n=2$ one
has $r>4$. Use the next incoming orientation on the final stay, so
that the wall just encountered is $w_-$. Its ideal deficit is zero
at the start of that stay. Let $U$ be the other deficit there and $D$
the time needed for the twist to recover. Integrating the frozen
rates gives
\begin{equation}\label{times}
 \begin{aligned}
 U&=
 \begin{cases}
 v+(r+1)d_1 & (n=1),\\
 (r-1)d_2 & (n=2),
 \end{cases}\\
 D&=\frac{(r^2-4)d_1+\bigl((r-2)^2-4\bigr)d_2}{4-t^2}.
 \end{aligned}
\end{equation}
For $n=2$ the first wall decays at logarithmic rate $1-r$ on the
second stay, which gives the second expression for $U$. Each
nonzero duration and $U$ lie in $[c_1m,CH]$ for a fixed $c_1>0$,
by \eqref{room} and the uniform speed bounds. The ideal return
\eqref{ideal} satisfies
\[
 \widehat h-\widehat z=U+(1-t)D,\qquad
 \widehat h+\widehat z=(1+t)D,\qquad
 \widehat h-h=d_1+d_2+D .
\]
In particular \eqref{room} controls the affine function $U+(1-t)\tau$
at $\tau=D$ even when it is decreasing.

We need bounded errors in the deficits and much smaller errors in
the speed parameter. For this section write $\err$ for a quantity
bounded in modulus by $C e^{-\gamma m}$ for some uniform $\gamma>0$.
The exponent can decrease a finite number of times within the
estimates for one block. For every fixed $d,\gamma>0$,
\begin{equation}\label{eq:exp-absorption}
 H^d e^{-\gamma m}
 \le K^d e^{-\gamma\eta K}
 \left((4/b^2)^d e^{-\gamma\eta K}\right)^i .
\end{equation}
The right side tends to zero uniformly in $i$ as $K\to\infty$.
Applying this to $\gamma/2$ shows that multiplying $\err$ by any
fixed power of $H$ still gives an exponentially small error. The
argument restarts at each section with its actual $\sigma_i$.

\subsection{Passages and the stays preceding walls}

\begin{lemma}\label{lem:passage-control}
Suppose a trial passage and a positive solution start at the same
rising threshold of the active amplitude. If the entry velocities
differ by $\err$ and the two inactive amplitudes of the solution
are $\err$, the solution has one corresponding passage. Its
duration, its profile on the common interval and its state at the
falling crossing differ from the trial values by $\err$. The
inactive amplitudes remain $\err$, and each of $u,v,f$ changes by
$O_\eps(1)$ during the passage. The duration and aligned profile of
the trial passage differ from the prescribed ones by $O_\eps(\delta_i)$.
\end{lemma}

\begin{proof}
For each $n$ take $\sigma$ in a sufficiently small closed
neighborhood of $U_n(I)$. By \eqref{integrals} and the speed
bounds, the isolated arcs between crossings, continued a little
beyond both ends, form a compact family for fixed $\eps$. Indeed
the crossing roots are simple, the active amplitude has a single
maximum above $\eps$, and the velocity is strictly monotone along
each isolated passage. Smooth dependence and transversality give
smooth crossing times locally in $\sigma$ and hence the last
estimate by compactness.

Use a fixed compact neighborhood of the extended arcs. Up to the
first exit from this neighborhood, Gronwall's inequality~\cite{ODE}
bounds the state error by $\err$ on these uniformly bounded time
intervals. This precludes exit for large $K$, and continuation
gives the estimate through the extended endpoint. The vector
field gives the same error for the derivatives. Near the two
crossings the active derivative has the indicated sign and
modulus bounded away from zero. On the intervening closed part
the active amplitude exceeds $\eps$ by a uniform positive amount.
Thus there is exactly one falling crossing, with time error $\err$,
and the inactive amplitudes stay below $\eps$. The bound on the
velocity of the flow also controls the state at the shifted end.
Finally the logarithmic rates in \eqref{ode} are bounded on the
chosen neighborhood, independently of how small the amplitudes are.
\end{proof}

At the initial twist the velocity agrees exactly with the trial
entry velocity by the definition of $\sigma$. The two walls are
at most $e^{-m}$. To apply Lemma~\ref{lem:passage-control} at a
wall, we must transfer the entry accuracy across a long stay. Differentiating
\eqref{integrals} along \eqref{ode} gives the identities
\begin{equation}\label{defects}
 \begin{aligned}
 K_F'&=\frac{2+F-p^2/2}{p^2}(w_+^2-w_-^2)
       -\frac{F}{2p}(w_+-w_-)^2,\\
 K_s'&=2F\bigl[p(p-s)+w_s^2\bigr]+2s(p-s)w_{-s}^2 .
 \end{aligned}
\end{equation}
We use the first identity only where $p$ stays away from zero.

\begin{lemma}\label{lem:wall-stays}
Under the hypotheses of Lemma~\ref{lem:deficit-room}, for $K$
sufficiently large the initial twist and the prescribed $n$ walls
occur in order, with the passage estimates of
Lemma~\ref{lem:passage-control}. The stay preceding wall $j$ has
length $d_j+O_\eps(1)$, bounded below by $c_2m$ for some $c_2>0$.
On that stay the velocity differs from the trial equilibrium
velocity by at most $1/40+8\eps$. At the fall of the last wall,
in the next incoming orientation, for $g=2-t^2/2$ one has
\begin{equation}\label{eq:last-entry}
 \begin{aligned}
 w_-&=\eps,\qquad K_-=(1+t)^2+\err,\qquad |p-t|<1/20,\\
 f&=gD+O_\eps(1),\qquad u=U+O_\eps(1).
 \end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:passage-control} first to the twist. For each
stay preceding a wall choose the orientation in which the growing
wall is $w_+$. Write $p_*$ for the trial velocity on the stay,
equal to $r$ for the first wall and $r-2$ for the second.

\smallhead{Continuation up to the next wall}
At a trial twist crossing the distance $e$ to the adjacent
equilibrium is the smaller root of
$e(4/\sigma-\sigma-e)=2\eps$, hence at most
$4\eps/(4/\sigma-\sigma)$. At a trial wall crossing it is bounded
by $\eps^2/|p_{\rm in}-s|$ by \eqref{integrals}, where $p_{\rm in}$
is the signed incoming equilibrium velocity. Both bounds are below
$1/200$, since $\sigma\le3/2$ for large $K$ and the incoming
wall speed is at least $13/5$. Including the preceding passage
error gives $|p(0)-p_*|\le1/40$ at the start of the stay.

Stop at $w_+=\eps$ or $|p-p_*|=1/20$. While all amplitudes are at
most $\eps$ and the velocity remains in this interval, \eqref{ode}
gives
\[
 F'/F\le-1,\qquad w_-'/w_-\le-1,\qquad
 1\le w_+'/w_+\le6.
\]
Thus neither decaying amplitude can exceed $\eps$. Moreover
\[
 |p'|\le 6F+w_+^2+w_-^2\le(w_+-6F-w_-)' .
\]
The increase of this last primitive is at most $8\eps$.
Consequently the velocity cannot exit. The state remains bounded
and $w_+$ grows at least exponentially, so continuation gives the
wall crossing in finite time. If its starting deficit is $L$, the
duration $d$ satisfies
\[
 (L+\log\eps)/6\le d\le L+\log\eps .
\]
On the first stay $L=u_i+O_\eps(1)$ by the twist estimate, hence
$c_2m\le d\le CH$ by \eqref{room}.

\smallhead{Matching at the midpoint}
On $[0,d]$ we have
\[
 F(\tau),w_-(\tau)\le\eps e^{-\tau},\qquad
 w_+(\tau)\le\eps e^{-(d-\tau)}.
\]
On the first half use the first integral of the preceding passage.
The next wall is $\err$ there. The third amplitude was already
$\err$ at the preceding fall and decays throughout the stay. Thus
\eqref{defects} and \eqref{eq:exp-absorption} give total drift
$\err$ in the preceding integral. At $d/2$ all amplitudes are
$\err$. The value of that integral at the preceding fall agrees
with the trial value to $\err$. Its outgoing equilibrium root is
simple and the velocity bound selects it, so $p(d/2)=p_*+\err$.
Specifically the twist integral at $F=0$ has derivative
$1/2-2/p^2$ near $p_*\ge13/5$. In the case of a preceding wall
the relevant derivative in this orientation is $2(p+1)$.

On the second half both $F$ and $w_-$ are $\err$. The second
identity in \eqref{defects} now gives
$K_+(d)=(p_*-1)^2+\err$. Since $w_+(d)=\eps$ and $p(d)>1$,
the entry velocity differs from
$1+\sqrt{(p_*-1)^2-\eps^2}$ by $\err$. This supplies exactly
the hypotheses of Lemma~\ref{lem:passage-control} for the next
wall.

\smallhead{Integrated errors}
Integrating $|p'|\le6F+w_+^2+w_-^2$ from the midpoint in either
direction yields
\[
 |p(\tau)-p_*|
 \le C_\eps\bigl(e^{-\tau}+e^{-(d-\tau)}\bigr)+\err
 \qquad (0\le\tau\le d).
\]
The time integral of the right side is bounded by
\eqref{eq:exp-absorption}. The remaining terms in the logarithmic
rate errors are bounded by a constant times $F+w_+^2+w_-^2$ and
also have bounded integral. In particular
$-\log\eps=L-(p_*-1)d+O_\eps(1)$. On the first stay this gives
$d=d_1+O_\eps(1)$, and the other wall reaches the first passage
with deficit $v_i+(r+1)d_1+O_\eps(1)$.

If $n=2$, the last deficit changes by $O_\eps(1)$ across that
passage. After reversing the orientation it is the new $L$, again
between a fixed multiple of $m$ and $CH$. The twist is already
$\err$ at the first wall and continues to decay. The same stopping
and midpoint estimates therefore apply to the second stay with
$p_*=r-2$, giving $d=d_2+O_\eps(1)$ and the second wall passage.
The first wall now has deficit $(r-1)d_2+O_\eps(1)$.

In both cases the accumulated twist deficit at the last fall is
\[
 \frac{r^2-4}{2}d_1+
 \frac{(r-2)^2-4}{2}d_2+O_\eps(1)=gD+O_\eps(1).
\]
Here the initial threshold and the changes across the bounded
passages contribute only $O_\eps(1)$. The estimates for the other
wall give $u=U+O_\eps(1)$ in the outgoing orientation.
The last trial wall has integral $(1+t)^2$ and outgoing equilibrium
speed $t$. The passage estimate and the crossing bound proved above
give the remaining statements in \eqref{eq:last-entry}.
\end{proof}

\subsection{The last stay and the competing wall}

\begin{lemma}\label{lem:twist-first}
Under the hypotheses of Lemma~\ref{lem:wall-stays}, the next rise
is a twist. Its waiting time $b_*$ satisfies $b_*=D+O_\eps(1)$
and $b_*\ge c_3m$ for some $c_3>0$. Throughout this stay
$|p-t|<0.034$ in the next incoming orientation. At its end,
\begin{equation}\label{eq:trial-output}
 X_{i+1}=M_{n_i}(\sigma_i)X_i+O_\eps(1),\qquad
 \sigma_{i+1}=T_{n_i}(\sigma_i)+\err.
\end{equation}
\end{lemma}

\begin{proof}
Reset time to zero at the fall of the last wall. Write
$x=w_+$, $d=w_-$, $f_0=f(0)$ and keep $g=2-t^2/2$.
Choose a uniform $B\ge0$ so that
$|f_0-gD|\le B$ and $|u(0)-U|\le B$ in \eqref{eq:last-entry}.
In particular $F(0)<\eps$ for large $K$.

\smallhead{Choice of a stopping level}
The three numbers $U$, $U+(1-t)D$ and $D$ are bounded below by
a fixed positive multiple of $m$. Choose $\alpha>0$ less than
one quarter of that multiple and less than the exponential rate
in \eqref{eq:last-entry}. Set $\lambda=e^{-\alpha m}$. By making
$K$ sufficiently large, independently of $i$, we obtain
\begin{equation}\label{eq:stopping-bounds}
 \begin{aligned}
 \min\{U,U+(1-t)D\}&\ge-\log\lambda+4(B+2),\\
 D&\ge-4\log\lambda+2(B+2-\log\eps),\\
 |K_-(0)-(1+t)^2|&\le\lambda,\qquad 2\lambda f_0\le10^{-3},\\
 \lambda&\le\min\{\eps,1/400000\}.
 \end{aligned}
\end{equation}
The bound involving $f_0$ uses $f_0=O(H)$ and
\eqref{eq:exp-absorption}. In particular $x(0)<\lambda$.

Stop at the first contact with any of
\[
 F=\eps,\qquad x=\lambda,\qquad |p-t|=1/20 .
\]
Until contact we have $0.55\le p\le1.65$, $d'\le-d$ and
$F'\ge F/2$ by \eqref{ode}. Thus $d\le\eps$ and the state remains
bounded. Continuation and the growth of $F$ give a contact by time
$2f_0$. All estimates below hold up to and including that contact.

\smallhead{The velocity cannot exit}
By \eqref{defects},
\[
 |K_-'|\le2F\bigl[p(p+1)+d^2\bigr]+2(p+1)x^2
       \le30F'+6\lambda^2 .
\]
On any prefix $[0,\tau]$ the last term contributes at most
$12\lambda^2 f_0\le0.006\lambda$. Since
$K_-=(p+1)^2+d^2$ and $p+t+2>1$, we obtain
\begin{equation}\label{eq:final-velocity}
 |p-t|\le |K_--(1+t)^2|+d^2
          \le30F+d^2+2\lambda<0.034.
\end{equation}

\smallhead{The competing wall cannot reach its stopping level}
Since $p+t\le13/4$, the exact rates give
\begin{align*}
 |u'-(1-t)|&\le F+|p-t|,\\
 |f'+g|&\le F+\tfrac{13}{8}|p-t|+\tfrac12(d^2+\lambda^2).
\end{align*}
By \eqref{eq:final-velocity}, both right sides are at most
$100F+5d+6\lambda+2\lambda^2$. This is bounded above by the
derivative of $200F-5d+(6\lambda+2\lambda^2)\tau$, whose increase
is at most $205\eps+(6\lambda+2\lambda^2)2f_0<2$ by
\eqref{eq:stopping-bounds}. Hence
\begin{equation}\label{eq:final-rates}
 |f(\tau)-g(D-\tau)|\le B+2,\qquad
 |u(\tau)-U-(1-t)\tau|\le B+2.
\end{equation}
As $f(\tau)\ge-\log\eps>0$ and $g\ge1/2$, the first estimate
implies $\tau\le D+2(B+2)$. The affine function $U+(1-t)\tau$
has its minimum on $[0,D]$ at an endpoint. Beyond $D$ it can
lose at most $2(B+2)$ since $|1-t|\le1$. The second estimate
and \eqref{eq:stopping-bounds} now yield
$u(\tau)\ge-\log\lambda+(B+2)>-\log\lambda$.
Thus $x$ cannot reach $\lambda$, and the first contact is the
transverse rise of $F$.

At that time $b_*$, \eqref{eq:final-rates} gives
$|b_*-D|\le2(B+2-\log\eps)$. In particular
$b_*\ge-4\log\lambda=4\alpha m$. Integrating the rate errors
from the actual initial data gives
$|u(b_*)-u(0)-(1-t)b_*|<2$. Since $h'=1-F$ and
$\int_0^{b_*}F\,\dd\tau\le2\eps$, the identity $v=2h-u$ gives
$|v(b_*)-v(0)-(1+t)b_*|\le3$. Substitution of
$u(0)=U+O_\eps(1)$ and $v(0)=-\log\eps$ proves the first estimate
in \eqref{eq:trial-output}.

\smallhead{The outgoing speed}
The bounded errors in \eqref{eq:final-rates} suffice for the
deficits. To recover the speed, use the midpoint once more.
There $F\le\eps e^{-b_*/4}\le\lambda$ and
$d\le\eps e^{-b_*/2}\le\lambda$, so \eqref{eq:final-velocity}
gives $p=t+O(\lambda)$. On the second half $x,d\le\lambda$,
whence $|K_F'|\le40\lambda^2$ by \eqref{defects}.
Since $b_*\lambda\le2f_0\lambda\le10^{-3}$, the total drift
is $O(\lambda)$. Evaluation at the midpoint and then at the
rise gives
\[
 2K_F(b_*)=t+4/t+O(\lambda).
\]
The smaller root is uniformly simple for $3/5\le t\le8/5$,
and $p(b_*)<2$ selects the rising branch. Thus
$\sigma_{i+1}=t+O(\lambda)$ as required.
\end{proof}

\subsection{Selection of a single initial velocity}

\begin{proposition}\label{prop:realization}
For every word satisfying \eqref{crit} and all sufficiently large
$K$, the initial conditions $F(0)=\eps$, $S_0=K$, $W_0=0$
admit a choice of $\sigma_0\in I_0$ giving a separated realization.
\end{proposition}

\begin{proof}
\smallhead{Uniform bounds on all finite prefixes}
Suppose the hypotheses of Lemma~\ref{lem:deficit-room} hold at
index $i$. Lemmas~\ref{lem:wall-stays} and~\ref{lem:twist-first}
construct the next return. By \eqref{eq:trial-output} and the
bound $CH\delta_i=O(1)$ for replacing $\sigma_i$ by $a_i$,
there are fixed constants $C_*,C,\gamma>0$ such that
\begin{equation}\label{eq:uniform-return}
 \begin{aligned}
 \|X_{i+1}-M_{n_i}(a_i)X_i\|_\infty&\le C_*,\\
 |\sigma_{i+1}-T_{n_i}(\sigma_i)|&\le C e^{-\gamma m}.
 \end{aligned}
\end{equation}
These constants are independent of $B_0$ once
$K\ge C_0(1+B_0)$ and $K$ exceeds a fixed lower bound.
Indeed the preceding estimates use the earlier errors only
through \eqref{room}. The bounded passage durations, threshold
offsets and integrated exponential tails give fixed bounds.
All products of exponentially small errors with powers of $H$
were bounded uniformly by \eqref{eq:exp-absorption}.

Choose $B_0=C_*+1$ and then $K$ large enough for all these
estimates. At $i=0$ there is no hypothesis on earlier errors.
Induction now gives \eqref{eq:uniform-return} whenever the initial
parameter meets the targets through $i$, regardless of whether
the next target is met.

\smallhead{Covering each successive target}
Increase $K$ once more so that $C e^{-\gamma m}\le\delta_i/2$
for every $i$, possible by \eqref{eq:exp-absorption} with $d=1$.
The function $T_{n_i}$ is decreasing,
$T_{n_i}(a_i)=a_{i+1}$ and $|T_{n_i}'|\ge3/2$ on $I_i$.
Since $\delta_{i+1}/\delta_i=a_i^2/4\le c^2/4<1$,
the actual next parameters corresponding to the two endpoints
of $I_i$ lie strictly on opposite sides of $I_{i+1}$.

On every retained interval the next parameter is a continuous
function of $\sigma_0$. Indeed the intended crossings are
transverse and all inactive amplitudes at each crossing are
strictly below $\eps$. Away from small neighborhoods of the
crossings the defining inequalities are strict on compact
subintervals of the finite itinerary. Continuous dependence and
the implicit function theorem~\cite[Lemma~6.9]{ODE} therefore
preserve the order of first hits locally and give continuous
hitting times.

For completeness we give the interval argument used in the
proof of \cite[Lemma~2.3]{BH}. Start with $J_0=I_0$ on the
initial parameter line. Suppose $J_i$ is a closed interval on
which all targets through $i$ hold and $\sigma_i$ takes the two
endpoint values of $I_i$ at the ends of $J_i$. Traverse $J_i$
in the direction for which $\sigma_{i+1}$ starts below $I_{i+1}$
and ends above it. Take the first hit of the upper endpoint of
$I_{i+1}$ and the last hit of its lower endpoint before that
first hit. These hits exist by continuity and compactness.
Between them the image stays in $I_{i+1}$, since a departure
would contradict one of the two choices of hit. The closed
interval between them is $J_{i+1}\subset J_i$. No monotonicity
of the actual return as a function of $\sigma_0$ is needed.

\smallhead{Passage to the infinite word}
The nested nonempty compact intervals have a common point.
For this initial parameter uniqueness of \eqref{ode} makes all
the finite solution segments agree on overlaps. Every stay in
block $i$ has length at least a fixed positive multiple of
$\eta K(i+1)$ by Lemmas~\ref{lem:wall-stays}
and~\ref{lem:twist-first}. The return times therefore tend to
infinity, giving a positive solution for all $y\ge0$.

It remains to compare with the prescribed chain in
Definition~\ref{def:separated}. On each stay the trial velocity
error is at most $\max\{1/40+8\eps,0.034\}$. For $K\ge1000$
both $\sigma_i$ and $a_i$ exceed $7/10$. Hence the difference
between trial and prescribed equilibrium velocities is bounded
by $4\delta_i/(7/10)^2<0.009$, including after any of the wall
reflections. The combined error is less than $1/20$.
Lemma~\ref{lem:passage-control} gives errors
$O_\eps(\delta_i)+\err$ in the passage durations and profiles,
which tend to zero. For the comparison, extend the trial passage
slightly past its falling crossing. The uniform derivative bound on
this extension controls the difference over any excess duration.
The orientation changes are the same for
both chains and preserve the comparison in fixed physical
labels. The compact passage families and the stay bounds yield
a bounded orbit. This proves the sufficiency of \eqref{crit}
for the realization assertion of Theorem~\ref{main}.
\end{proof}
\section{The time scale of a separated realization}\label{size}

Fix a separated realization of the word $(n_i)_{i\ge0}$. We now work only with
the defining properties of this realization. In particular, we assume neither
the bound \eqref{crit} nor a rate of convergence to the boundary passages.
Constants in this section and the next may depend on the realization and on the
fixed threshold $\eps$.

\begin{proposition}[Time and twist count]\label{prop:time}
Let $y_i$ denote the successive rising twist times, $R(y)=e^{-y}$, and
$N(y)=\#\{i:y_i\le y\}$. Then
\begin{equation}\label{hsize}
 h_i\asymp A_i\asymp Q_i^2\asymp 1+\log\frac{R(y_0)}{R(y_i)} .
\end{equation}
More precisely,
\begin{equation}\label{clock}
 \log\frac{R(y_0)}{R(y_i)}=y_i-y_0=h_i-h_0+\log A_i+O(1).
\end{equation}
As $R(y)\to0$, the number of twists satisfies
\[
 N(y)\asymp\log\!\left(1+\log\frac{R(y_0)}{R(y)}\right).
\]
\end{proposition}

On an isolated twist, integration of $p'/p=F$ gives the contribution
$\log(4/a_i^2)$ to the twist integral. The sum of these contributions through
block $i-1$ is $\log A_i$. To justify this comparison on a positive orbit we
need a bounded cumulative error. Passage convergence alone supplies no summable
bound on the errors. We first identify the stays that provide exponential
decay on the scale $h_i$. Where this estimate is unavailable, we estimate three
successive pulses together.

\subsection{The location of the shorter stays}

\begin{lemma}[Velocity and wall imbalance]\label{lem:stays}
We have $h_i\to\infty$ and $y_{i+1}-y_i=O(h_i)$. On each stay of block $i$ the
midpoint velocity differs from its prescribed equilibrium value by $o(1)$. At
the rising twist sections,
\[
 h_{i+1}\asymp h_i,\qquad \frac{z_i}{h_i}=r_i+o(1).
\]
\end{lemma}

\begin{proof}
Both walls tend to zero at the rising twists by passage convergence, so
$h_i\to\infty$. The reference passage times are uniformly bounded by compactness
and transversality, hence the actual times are bounded as well. Convergence
extends to the falling crossings, since the two durations differ by $o(1)$ and
the derivatives on both passages are bounded.

Let $B$ bound the absolute logarithmic rates of the three amplitudes along the
solution, as allowed by boundedness and \eqref{ode}. At $y_i$ each wall deficit
is at most $2h_i$ and the twist deficit is $-\log\eps$. If a stay begins $t$
units of time into the block, the amplitude due to rise has deficit at most
$2h_i+O(1)+Bt$. Its logarithmic growth rate is at least $\mu$, so the stay lasts
at most
\[
 \mu^{-1}\bigl(2h_i+O(1)+Bt\bigr).
\]
Iterating this bound over at most three stays, with bounded passages between
them, proves the asserted duration estimate.

On a stay $[t_0,t_1]$ denote the prescribed signed velocity by $P$. For the next
pulse let $g$ be the active amplitude, $g_1,g_2$ the other amplitudes, $K$ the
corresponding integral in \eqref{integrals}, and $K_0$ its value at the
equilibrium with velocity $P$. Each amplitude decays from one of the two ends
with exponential rate at least $\mu$. In particular,
\begin{equation}\label{eq:staymass}
 \int_{t_0}^{t_1}(\sqrt F+\sqrt{w_+}+\sqrt{w_-})\,\dd y
 \le 6\sqrt\eps/\mu .
\end{equation}
Since $1/2\le |p|\le6$, equation \eqref{defects} gives $|K'|\le100(g_1+g_2)$.
Applying the same exponential bounds on $[t,t_1]$ gives
\[
 |K(t)-K(t_1)|\le \frac{100}{\mu}
       \sum_{\nu=1}^2\bigl(g_\nu(t)+g_\nu(t_1)\bigr).
\]
The rising crossing of the next passage has $K(t_1)=K_0+o(1)$ and
$g_\nu(t_1)=o(1)$ by convergence to the boundary profile.

For the respective choices of $K_0$ we have
\begin{align*}
 K_F-K_0&=(p-P)\left(\tfrac12-\frac{2}{pP}\right)+F/p,\\
 K_s-K_0&=(p-P)(p+P-2s)+w_s^2 .
\end{align*}
On approach to a twist, $|P|\le3/2$ and $|p-P|\le1/20$, so the first coefficient
of $p-P$ has modulus greater than $1/3$. On approach to a wall, $sP\ge27/10$
gives $|p+P-2s|>3$. Thus $|p-P|\le10(|K-K_0|+g)$ and
\[
 |p-P|\le o(1)+C(F+w_++w_-)
\]
uniformly on the stay. The exponential bounds tend to zero at the midpoint
because the stay lengths diverge. Integration using \eqref{eq:staymass} gives
\[
 \int_{t_0}^{t_1}|p-P|\,\dd y=o(1)(t_1-t_0)+O(1).
\]

We can now replace $(h',z',f')$ on each stay by $(1,P,P^2/2-2)$ with an
integrated error $o(h_i)$. Indeed the pointwise error is bounded by a constant
times $|p-P|+F+w_+^2+w_-^2$, and the block has length $O(h_i)$. Evaluate
$\calB,\calD$ of Section~\ref{linear} with the prescribed constant velocity on
each stay. Their changes along the stay are $o(h_i)$, since they are linear in
$(h,z,f)$ and constant for the frozen rates. Each passage changes $(h,z,f)$ by
$O(1)$. At a wall of sign $s$, $z=sh+O(1)$ at the crossings, so changing $P$ to
$2s-P$ reverses $\calB$ and preserves $\calD$ up to $O(1)$. Reorientation
cancels the net sign of $\calB$.

The initial twist ends with $f=-\log\eps$, and the next begins at this same
level. Solving the two transport equations with velocities $4/a_i$ and $a_{i+1}$
as in \eqref{ideal} now yields
\[
 (h_{i+1},z_{i+1})=M_{n_i}(a_i)(h_i,z_i)+o(h_i).
\]
Here $4-a_{i+1}^2$ is bounded away from zero. Since $0\le n_i h_i-z_i\le3h_i$,
\eqref{ideal} gives $h_{i+1}\asymp h_i$. By \eqref{rows} and \eqref{diagonal},
$S_i\asymp h_i$, $W_i=O(h_i)$ and
\[
 \frac{W_{i+1}}{S_{i+1}}
    =-\frac{a_i^2}{4}\frac{W_i}{S_i}+o(1).
\]
The limsup of the absolute ratios is at most $c^2/4<1$ times itself. It
therefore vanishes, and \eqref{rows} gives the stated imbalance.
\end{proof}

Group each occurrence of $12$ into a pair and leave the remaining digits single.
These occurrences are disjoint. For a group $[i,j)$ we call a stay \emph{long}
if its length is comparable to $h_i$ with constants uniform over the groups
under consideration.

\begin{lemma}[Separation between groups]\label{lem:groups}
For every sufficiently late group $[i,j)$, all stays of a single digit are long,
and the last three stays of a pair are long. There are constants $\kappa>0$ and
$C<\infty$ such that
\begin{equation}\label{growth}
 (1+\kappa)h_i\le h_j\le Ch_i .
\end{equation}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:stays}, small $u_i/h_i=1-z_i/h_i$ forces $r_i$ close to $1$
and hence $(a_i,l_i)$ close to $(c,b)$, as in Lemma~\ref{margin}. The disjoint
branch images and $c=U_1(U_2(c))$ force $n_i n_{i+1}=12$. Likewise small
$v_i/h_i$ forces $(a_i,l_i)$ close to $(b,c)$, so $n_{i-1}n_i=12$. A group
cannot begin at the second digit of a pair. Consequently $v_i\gtrsim h_i$ at
every late group entrance, and $u_i\gtrsim h_i$ at each single digit.

All stay lengths in the group are $O(h_i)$ by Lemma~\ref{lem:stays}. For the
lower bounds, a deficit of order $h_i$ takes time at least a constant times
$h_i$ to recover, by the upper rate bound. Decay over a long stay creates such a
deficit by the lower rate bound $\mu$, and a bounded passage can change it only
by $O(1)$. For a single digit, the first wall thus needs a long stay to recover
$u_i$. During that stay the twist and the opposite wall decay. If there is a
second wall it must recover next, while the twist continues to decay. In either
case the final stay, during which the twist recovers, is long.

For a pair, fix the labels at entry. The pulse order is $F,w_+,F,w_-,w_+$. On
the first two stays the prescribed velocities are $2+a_{i+1}$ and $-a_{i+1}$
with $a_{i+1}\in U_2(I)\subset[7/10,9/10]$. Thus $w_-$ decays on both, and its
initial deficit $v_i$ still has to be recovered after the second twist. This
gives a long third stay. The wall $w_+$ then has to recover its loss on that
stay, and the twist has to recover its losses on both wall approaches. This
proves the other two lower bounds.

The group duration is therefore comparable to $h_i$. Its integral of $F$ is
bounded by \eqref{eq:staymass} and bounded passage durations. Integrating
$h'=1-F$ proves \eqref{growth} for all sufficiently late groups.
\end{proof}

\subsection{Integration between long stays}

For each late group entrance $i$, let $\bar y_i$ be the midpoint of the stay
immediately preceding $y_i$, and let $P_i$ be the velocity there in the incoming
orientation of block $i$. This stay is long on the scale $h_i$ by
\eqref{growth}. Lemma~\ref{lem:stays} gives $P_i=a_i+o(1)$. We write
\[
 \err=O(e^{-\gamma h_i})
\]
on group $[i,j)$, decreasing $\gamma>0$ a finite number of times to absorb fixed
powers of $h_i$. At every long-stay midpoint in $[\bar y_i,\bar y_j]$ each
amplitude is $\err$. Indeed, the stay length is at least $c_0h_i$
for some uniform $c_0>0$. Integrating its logarithmic rate from the
endpoint with the larger amplitude gives the midpoint bound
$\eps e^{-\mu c_0 h_i/2}$. In the estimates below an interval of length
$O(h_i)$ costs at most a factor $O(h_i)$ on integration, absorbed by
reducing $\gamma$.

\smallhead{Isolated passages}
Consider a passage between long stays whose two inactive amplitudes are $\err$
at the rising crossing. They remain $\err$ across the bounded passage, by the
bounded logarithmic rates. On the adjacent half stays monotonicity and the
midpoint bounds give the same estimate. Thus \eqref{defects} gives a change
$\err$ in the active first integral between midpoints. For a twist, $|p|$ stays
bounded below by the stay conditions and convergence to the reference passage.
By Lemma~\ref{lem:stays}, the two midpoint velocities approach distinct branches
of the corresponding quadratic in \eqref{integrals}. The roots are uniformly
simple. Consequently the midpoint maps for incoming signed velocity $P$ are
\[
 P\longmapsto 4/P+\err\quad\text{or}\quad
 P\longmapsto 2s-P+\err
\]
for a twist or a wall of sign $s$, respectively. On the twist interval
$p'/p=F+\err$, so the integral of $F$ is $\log(4/P^2)+\err$. On a wall interval
the integral is $\err$.

For a single digit, the entrance bounds on $u_i,v_i$ give the required smallness
at the twist. At each subsequent wall the inactive amplitudes have decayed on
the preceding long stay. After reorientation we obtain
\begin{equation}\label{eq:singleint}
 P_j=T_{n_i}(P_i)+\err,\qquad
 \int_{\bar y_i}^{\bar y_j}F\,\dd y=\log(4/P_i^2)+\err .
\end{equation}
For the boundary twist this factor can also be recovered from the conserved
quantity $\pi_P-2\pi_\lambda=2\pi_\lambda(w_{\rm BIW}-1)$ in \cite{BIW},
Eqs.~(60)--(62). At spatial angle $\pi$ in the incoming orientation, $w_{\rm
BIW}=1-p$, so $\pi_{\lambda,\rm out}/\pi_{\lambda,\rm in}=P_i^2/4$.

\smallhead{The first three pulses of a pair}
Keep the labels at entry to a $12$ group and put $x=w_+$, $d=w_-$. Let $m'$
denote the midpoint of the first long stay of the second block, between the
second twist and the rise of $d$. Write $P=P_i$ and $Q=p(m')$ in the same
orientation. Define a local factor $A$ on $[\bar y_i,m']$ by
\[
 A'=-FA,\qquad A(\bar y_i)=1,\qquad A_{\rm out}=A(m').
\]
This factor is reset at each pair and is distinct from the product $A_i$. Since
the twist integral is bounded on this interval, $A$ is bounded above by one and
below by a positive constant.

\begin{lemma}[Joint estimate for two twists and a wall]\label{lem:three}
On $[\bar y_i,m']$ we have $d=\err$. The velocity and the twist integral satisfy
\begin{equation}\label{pair}
 Q=\frac{2P}{P-2}+\err,\qquad
 A_{\rm out}=\frac{4-P^2}{4(1-Q)}+\err
            =\frac{P^2}{4}\frac{T_1(P)^2}{4}+\err .
\end{equation}
\end{lemma}

\begin{proof}
At the first rising twist, $v_i\gtrsim h_i$. The wall $d$ decays on the two
intervening stays and $\log d$ changes by $O(1)$ across each passage. On the
initial half stay $d$ decreases from its midpoint value, and on the final half
stay it increases to its midpoint value. Both values are $\err$. This controls
$d$ even if the two intervening stays are short compared with $h_i$.

We use the commutator representation of Lax~\cite{Lax} for an open Toda chain.
For the Toda integrals and related infinite and periodic chains see
\cite{Flaschka,Manakov}. We use the finite-chain formulation of
Moser~\cite{Moser}, Section~2. Write $\dot g=Ag'$, so that the new time
differential is $A^{-1}\dd y$. Set
\begin{equation}\label{matrix}
\begin{aligned}
 X&=2A^2F,\qquad Y=A^2x^2,\\
 \alpha&=A(2-F-p^2/2-x^2/2),\qquad \beta=2A(p-1),\\
 (\lambda_1,\lambda_2,\lambda_3)&=\tfrac13(2\alpha+\beta,\beta-\alpha,-\alpha-2\beta),\\
 M&=\begin{pmatrix}
 \lambda_1&\sqrt X&0\\
 \sqrt X&\lambda_2&\sqrt Y\\
 0&\sqrt Y&\lambda_3
 \end{pmatrix}.
\end{aligned}
\end{equation}
In particular $\tr M=0$, $\lambda_1-\lambda_2=\alpha$ and
$\lambda_2-\lambda_3=\beta$. Logarithmic differentiation of $X,Y$ and
substitution of \eqref{ode} into the gap equations give
\begin{align*}
 \dot X/X&=\alpha+A(xd-d^2/2), & \dot Y/Y&=\beta,\\
 \dot\alpha&=-2X+Y+A^2[(F/2-p)d^2-Fxd], &
 \dot\beta&=X-2Y+2A^2d^2 .
\end{align*}
Thus $(\dot\lambda_1,\dot\lambda_2,\dot\lambda_3)=(-X,X-Y,Y)+\err$. Define the
skew-symmetric matrix $\Omega$ by $\Omega_{kl}=-M_{kl}/2$ for $k<l$. The
diagonal equations and the logarithmic derivatives of the off-diagonal entries
give
\begin{equation}\label{eq:lax}
 \dot M=[\Omega,M]+\err .
\end{equation}
For $d=0$ this is the open three-site Toda equation with the generator in
\cite{Moser}, Eq.~(2.7), multiplied by $-1/2$.

Cyclicity of the trace annihilates $\tr(M^{k-1}[\Omega,M])$ for $k=2,3$. The
entries of $M$ are bounded, so the derivatives of $\tr(M^2)$ and $\det
M=\tr(M^3)/3$ are $\err$. Their total variations are also $\err$ because the
rescaled interval has length $O(h_i)$.

We next justify the reversal of diagonal order in this perturbed setting,
corresponding to open Toda scattering \cite{Moser}, p.~474. At entry $P$
approaches the interval $U_1(U_2(I))\subset(1,2)$, and at exit $Q$ approaches
$-4-I$, by Lemma~\ref{lem:stays}. Thus the two gaps are uniformly positive at
entry and uniformly negative at exit. The off-diagonal entries are $\err$ at
both endpoints. It follows that the two diagonal cubics
$\prod_{k=1}^3(\zeta-\lambda_k)$ differ coefficientwise by $\err$, since each
differs by $\err$ from the corresponding characteristic polynomial
\[
 \zeta^3-\tfrac12\tr(M^2)\zeta-\det M.
\]
At every outgoing diagonal entry the incoming cubic therefore has value $\err$.
At least two factors have modulus at least half the minimum incoming gap, so the
third factor is $\err$. The outgoing gaps preclude two matches to the same
entry. The opposite orderings give
\[
 (\alpha,\beta)_{\rm out}=(-\beta,-\alpha)_{\rm in}+\err .
\]

At each endpoint $\alpha/\beta=G(p)+\err$, where
\[
 G(p)=\frac{4-p^2}{4(p-1)},\qquad
 G\!\left(\frac{2p}{p-2}\right)G(p)=1,\qquad
 G'(p)=-\frac{p^2-2p+4}{4(p-1)^2}.
\]
The gap reversal gives $G(Q)=1/G(P)+\err$. Since $|G'|$ is bounded below on the
negative branch, this gives the first assertion of \eqref{pair}. The equation
$\beta_{\rm out}=-\alpha_{\rm in}+\err$ then gives the second, using
$(2-P)^2/4=P^2 T_1(P)^2/16$.
\end{proof}

\begin{remark}[The combined kinetic--twist law]
The leading terms of \eqref{pair} agree with the combined law and energy of
Berger, Isenberg and Weaver~\cite{BIW}, Eqs.~(68)--(69). With $w=1-P$ the
velocity law reads $1-Q=(3-w)/(1+w)+\err$. In their notation take $\sigma=1$,
$\tau=y$ and the torus at spatial angle $\pi$ in the chosen orientation, where
the first wall is kinetic. Their Eqs.~(3)--(6), (11), (16) and (19) give
\[
 \pi_\lambda=R_s/2,\qquad A=\pi_\lambda/\pi_{\lambda,\rm in},\qquad
 e^{P_{\rm BIW}}\partial_\tau Q_{\rm BIW}=x-d .
\]
Here $R_s$ denotes the derivative in the geometric coordinates of
Section~\ref{vac}. The twist term divided by $\pi_\lambda$ is $2F$. Dividing
their energy by $\pi_{\lambda,\rm in}$ and differentiating with \eqref{ode}
yields
\[
 \mathcal E=A[(1-p)^2+3+(x-d)^2+2F],\qquad
 \mathcal E'=4Ad(x-d).
\]
For $d=0$ the energy is conserved. At zero-amplitude endpoints the limiting
velocity law gives
\[
 A_{\rm out}=\frac{(1-P)^2+3}{(1-Q)^2+3}=\frac{(2-P)^2}{4}.
\]
For positive $d$ the integrated energy defect is $\err$. Lemma~\ref{lem:three}
controls the velocity to the same accuracy without a lower bound on the two
intervening stays relative to $h_i$.
\end{remark}

\subsection{Summation of the twist integrals}

\begin{lemma}[Accumulated twist integral]\label{lem:integral}
At each late group entrance $P_i=a_i+\err$. At all rising twists,
\begin{equation}\label{accum}
 J(y)=\int_{y_0}^y F(t)\,\dd t,\qquad J(y_i)=\log A_i+O(1).
\end{equation}
\end{lemma}

\begin{proof}
For a pair, it remains to follow the walls $d,x$ after $m'$. The inactive wall
at each rise has decayed on the preceding long stay, and the twist decays on
both approaches. The isolated estimates therefore apply, giving velocities
$-2-Q$ and $4+Q$ up to $\err$ and a twist integral of $\err$ over these
two intervals. Reflection and \eqref{pair} give
\[
 P_j=-Q-4+\err=T_2(T_1(P_i))+\err .
\]
Together with \eqref{eq:singleint}, this gives the appropriate composition of
the forward maps for either group. The inverse branches $U_n$ contract on a
fixed neighborhood of $I$. Since $P_i-a_i=o(1)$, applying the inverse
composition gives
\[
 |P_i-a_i|\le\theta_0 |P_j-a_j|+C e^{-\gamma h_i},\qquad 0<\theta_0<1 .
\]
After iteration over $m$ groups the terminal error is $O(\theta_0^m)$. By
\eqref{growth} the other errors sum to at most $Ce^{-\gamma h_i}/(1-\theta_0)$.
Letting $m\to\infty$ gives $P_i=a_i+\err$.

In a pair this also gives $T_1(P_i)=a_{i+1}+\err$. Taking $-\log A_{\rm out}$ in
\eqref{pair} and using \eqref{eq:singleint} for single digits yields in both
cases
\[
 \int_{\bar y_i}^{\bar y_j} F\,\dd y
     =\sum_{\nu=i}^{j-1}\log(4/a_\nu^2)+\err .
\]
The errors are summable by \eqref{growth}. Sum first over consecutive complete
groups, so the intermediate midpoints are shared exactly. Only the two ends of
the total integral must then be shifted to rising sections. Their contributions
are bounded by \eqref{eq:staymass} and the passage bounds. A fixed initial
segment and a possible incomplete final pair also have bounded cost, proving
\eqref{accum}.
\end{proof}

\subsection{An integrating factor for the wall logarithms}

\begin{proof}[Proof of Proposition~\ref{prop:time}]
The estimate for $J$ gives the desired scale once we find a quantity comparable
to $h_i$ whose growth is governed by $F$. In fixed labels set $x=w_+$, $d=w_-$
and
\[
 M_0=4+E+2F,\qquad \calQ=M_0 h-2pz+2f.
\]
This expression extends the frozen quantity $\calD$ and is unchanged under
reflection. Equation \eqref{ode} gives $E'=2FE-2(x-d)^2$, hence
$M_0'=FM_0-2(x-d)^2$. Using $h'=1-F$, $z'=p$ and $f'=E/2-2-F$ we obtain
\begin{align*}
 \calQ'-F\calQ
 &=-2(x-d)^2h+2(x^2-d^2)z+2(x-d)^2-F(M_0+2f)\\
 &=-2x^2u-2d^2v+4xdh+2(x-d)^2-F(M_0+2f).
\end{align*}
Since $r|\log r|=O(\sqrt r)$ on bounded positive intervals and $2|h|\le
|u|+|v|$, the last line is bounded in modulus by $C(\sqrt x+\sqrt d+\sqrt F)$.
The integral of this bound per block is uniformly bounded by \eqref{eq:staymass}
and boundedness on the passages.

As $J$ is increasing, the total variation of $e^{-J}\calQ$ on block $i$ is at
most $Ce^{-J(y_i)}$. By \eqref{accum} and $A_{i+1}/A_i\ge4/c^2>1$,
\[
 \sum_{\nu\ge i}e^{-J(y_\nu)}=O(A_i^{-1})=O(e^{-J(y_i)}).
\]
Thus $e^{-J}\calQ$ has a finite limit $C_*$, and the tail estimate gives
\[
 \calQ(y_i)=C_*e^{J(y_i)}+O(1).
\]
At a rising section $|z_i|\le h_i$, $f=-\log\eps$ and $M_0-2|p|\ge3+(|p|-1)^2$.
Hence $\calQ(y_i)\asymp h_i\to\infty$, forcing $C_*>0$. It follows that
$h_i\asymp A_i$. Integrating $h'=1-F$ gives \eqref{clock} by \eqref{accum}.
Since $\log A_i=o(A_i)$, \eqref{scale} proves all comparisons in \eqref{hsize}.

For $y_i\le y<y_{i+1}$ we have $N(y)=i+1$. By \eqref{den}, $Q_{i+1}\le3Q_i$ and
$Q_{i+2}\ge2Q_i$, so $2^{i-1}\le Q_i^2\le9^i$ for $i\ge1$. Using \eqref{hsize}
at both ends gives
\[
 (i-1)\log 2-O(1)
 \le\log\!\left(1+\log\frac{R(y_0)}{R(y)}\right)
 \le(i+1)\log 9+O(1).
\]
The count follows since $y_i\to\infty$.
\end{proof}
\section{The loss of relative amplitude along an alternating run}\label{loss}

On the limiting periodic chain, one pair $12$ restores the incoming speed. In
the orientation at entry, put $x=w_+$ and $d=w_-$. The signed velocities are
\begin{equation}\label{chain}
 c\xrightarrow{F}2+b\xrightarrow{x}-b\xrightarrow{F}-(4+c)
       \xrightarrow{d}2+c\xrightarrow{x}-c .
\end{equation}
The two competing amplitudes $\sqrt F$ and $x$ have equal linearized logarithmic
rates at the initial equilibrium, since $1-c^2/4=c-1$. This equality makes the
change of their ratio across the pulses decisive.

In the Kasner-epoch approximation of \cite{BIW}, Eqs.~(38) and (41), the
corresponding exponents for $x^2$ and $F$ on the torus at spatial angle $\pi$
are $2(p-1)$ and $2-p^2/2$, with $w_{\rm BIW}=1-p$. In the extended Kasner
parameter, $\check u=-c/2=1-\sqrt3$ is the equal-eigenvalue point of the Bianchi
$\mathrm{VI}_{-1/9}$ network with alternating era lengths $2,1$ in \cite{LU},
Section~4.3 of the preprint. Our digits count walls per twist.

\subsection{Measurements at the entrance to a pair}

Consider $N$ consecutive pairs $12$ beginning at a late index $s$ of the fixed
realization. Each pair is a complete group. For $0\le j<N$ put $i=s+2j$. Use the
incoming orientation of pair $j$ and record
\[
 H_j=h(y_i),\qquad
 Z_j=Z(\bar y_i),\qquad Z=u-f/2=\log\frac{\sqrt F}{x}.
\]
Thus the scale is measured at the rising twist and the ratio at the midpoint of
the preceding stay. Define $Z_N$ at the last outgoing midpoint in the next
incoming orientation. Within one pair the labels are held fixed until the final
reflection.

The same contraction controls the influence of the future digits and
the growth of the elapsed time. Put $V=U_1\circ U_2$ and
$\theta=(2-\sqrt3)^2$. The coordinate $\Phi(t)=(c-t)/(t+2+2\sqrt3)$
used in Lemma~\ref{margin} satisfies $\Phi\circ V=\theta\Phi$.
Since $\Phi(c)=0$ and $|\Phi'|$ is bounded above and away from zero on
$I$, the identity $a_i=V^{N-j}(a_{s+2N})$ gives
$|a_i-c|\le C\theta^{N-j}$ uniformly in the subsequent tail.
Differentiating $\Phi\circ V^j=\theta^j\Phi$ and using the chain
rule as in Lemma~\ref{margin} yields
\begin{equation}\label{eq:pairedscale}
 \frac{A_s}{A_{s+2j}}=|(V^j)'(a_{s+2j})|\asymp\theta^j,
 \qquad H_j\asymp H_0\theta^{-j},
\end{equation}
where the second comparison uses Proposition~\ref{prop:time}.
The constants are independent of $s,N,j$. Write
\[
 \delta_j=\theta^{N-j}+e^{-\gamma H_j},\qquad
 \delta=\delta_j,\qquad \err=O(e^{-\gamma H_j}).
\]
We choose $\gamma>0$ small enough to absorb fixed powers of $H_j$ in the
exponential estimates of Section~\ref{size}. Lemmas~\ref{lem:three} and
\ref{lem:integral} give the first two velocities in the following estimate.
Applying the last two wall maps of \eqref{chain} then gives the remaining ones.
In the fixed orientation, the velocities at $\bar y_i$ and the last three stay
midpoints are, in order,
\begin{equation}\label{eq:fourmid}
 \bigl(c,-(4+c),2+c,-c\bigr)+O(\delta).
\end{equation}
This estimate does not require exponential accuracy at either of the two
intermediate stays between the first three pulses.

\begin{lemma}[Loss over one pair]\label{drift}
For all sufficiently large $s$ and $N-j$, uniformly over the runs and the indicated pairs,
\begin{align}
 Z_{j+1}-Z_j&=-\chi+O(H_j\delta_j),\qquad
       \chi=\log\frac{3+c}{1+c}>0,\label{lossstep}\\
 Z_j&=u_i+\tfrac12\log\eps+O(1+H_j\delta_j).\label{secvalue}
\end{align}
\end{lemma}

We prove the lemma in two steps. On the first three pulses a correction to $Z$
has small derivative and almost equal endpoint values. The remaining walls
contribute two different constants, whose difference gives the loss in
\eqref{lossstep}.

\subsection{Logarithmic corrections on the first three pulses}

Use the variables of \eqref{matrix} on $[\bar y_i,m']$. Set
$\lambda=2(c-1)=(4-c^2)/2>0$. The incoming gaps are
$(\lambda,\lambda)+O(\delta)$ by \eqref{eq:fourmid}, and the incoming
off-diagonal entries are $\err$. The variation estimates in
Lemma~\ref{lem:three} give, throughout this interval,
\[
 \mathcal I=\tfrac12\tr(M^2)=\lambda^2+O(\delta),\qquad
 \Delta=\det M=O(\delta).
\]
The lower principal minor $D=\lambda_2\lambda_3-Y$ satisfies
\begin{equation}\label{eq:minor}
 D=\lambda_1^2+X-\mathcal I,\qquad \Delta=\lambda_1D-X\lambda_3 .
\end{equation}
The first identity follows from $\tr M=0$ and the second by expansion in the
first row. When $\Delta=0$ the ratios $\lambda_3/\lambda_1$ and $D/X$ agree
wherever both are defined. This suggests using the two corrections
\[
 \Psi_0=Z+\tfrac32\log|\lambda_3/\lambda_1|,\qquad
 \Psi_1=Z+\tfrac32\log|D/X|.
\]

To keep track of the small wall $d$ define
\[
 T_d=A(xd-d^2/2),\qquad
 (r_1,r_2,r_3)=(\dot\lambda_1+X,\dot\lambda_2-X+Y,\dot\lambda_3-Y).
\]
Each of these remainders is $\err$ by the equations preceding \eqref{eq:lax}.
Since $Z=\tfrac12\log(X/(2Y))$, we get
\begin{align*}
 \dot Z&=-\tfrac32\lambda_2+\tfrac12T_d,\qquad
 \dot X/X=\lambda_1-\lambda_2+T_d,\\
 \dot D&=X\lambda_3+\lambda_3 r_2+\lambda_2 r_3 .
\end{align*}
Indeed the terms in $Y$ in $\dot D$ cancel against $\dot
Y=(\lambda_2-\lambda_3)Y$. Differentiating the corrections and using
\eqref{eq:minor} gives
\begin{align*}
 \dot\Psi_0+\frac{3\Delta}{2\lambda_1\lambda_3}
   &=\tfrac12 T_d+\tfrac32(r_3/\lambda_3-r_1/\lambda_1),\\
 \dot\Psi_1+\frac{3\Delta}{2D}
   &=-T_d+\frac{3(\lambda_3 r_2+\lambda_2 r_3)}{2D}.
\end{align*}
Thus, on intervals where the respective denominators are bounded away from zero,
\begin{equation}\label{wdot}
 \dot\Psi_0=-\frac{3\Delta}{2\lambda_1\lambda_3}+\err,\qquad
 \dot\Psi_1=-\frac{3\Delta}{2D}+\err .
\end{equation}
Even an exponentially small $X$ causes no loss in the second identity, since
only its logarithmic derivative enters.

\begin{lemma}[Choice of correction]\label{lem:switch}
Let $t_1$ be the falling crossing of the first twist and $t_2$ the rising
crossing of the second twist. For sufficiently large $s$ and $N-j$ there is a
constant $c_\eps>0$ independent of the run such that
\[
 \begin{aligned}
 D&\le-\lambda^2/2 &&\text{on }[t_1,t_2],\\
 |\lambda_1\lambda_3|&\ge c_\eps
      &&\text{on }[\bar y_i,t_1]\cup[t_2,m'] .
 \end{aligned}
\]
At both switches $\Psi_1-\Psi_0=O_\eps(\delta)$.
\end{lemma}

\begin{proof}
The equilibrium velocities adjacent to $t_1,t_2$ are $2+a_{i+1}$ and $-a_{i+1}$.
The tail at $i+1$ agrees with the expansion of $b$ for at least $2(N-j)-1$
digits. Since $|U'_n|\le3/4$ on $I$,
\[
 |a_{i+1}-b|\le(c-b)(3/4)^{2(N-j)-1}<10^{-3}
 \quad\text{for }N-j\ge32 .
\]
For an incoming twist speed $a\in I$ the displacement of either boundary
crossing from the adjacent equilibrium satisfies
$e(4/a-a-e)=2\eps$ with the smaller root $e\le4\eps/(4/a-a)<4\cdot10^{-3}$.
Passage convergence at both crossings now places the switch velocities within
$1/100$ of $1+\sqrt3$ and $1-\sqrt3$, respectively, for late entries.

From \eqref{matrix},
\[
 3\lambda_1/A=3-(p-1)^2-2F-x^2,\qquad
 \lambda_3/A=-\lambda_1/(2A)-(p-1).
\]
At the switches $F=\eps$ and $x\le\eps$, so $|\lambda_1|<1/20$, and $\lambda_3$
is negative at $t_1$ and positive at $t_2$, with modulus bounded below by a
positive constant because $A$ has a positive lower bound. Integrating
$\dot\lambda_1=-X+\err$ between the switches bounds $\lambda_1$ between its
endpoint values up to $\err$. In particular $|\lambda_1|\le1/10$ there.
Throughout this middle interval $F\le\eps$ by separation, hence $X\le2\eps$.
Since $\lambda>4/5$, we have $\lambda_1^2+X\le\lambda^2/4$ and, for sufficiently
large $s,N-j$, $\mathcal I\ge3\lambda^2/4$. The first identity of
\eqref{eq:minor} gives the bound for $D$.

At the switches $X=2A^2\eps$ has a positive lower bound for fixed $\eps$.
Increasing the lower bounds on $s,N-j$ makes $|\Delta|\le |X\lambda_3|/2$ there.
Thus $\lambda_1D=X\lambda_3+\Delta$ and boundedness of $D$ give a positive lower
bound for $|\lambda_1|$ at both switches. As $D<0$, $\lambda_1$ is positive at
$t_1$ and negative at $t_2$. Integrating $\dot\lambda_1=-X+\err$ and
$\dot\lambda_3=Y+\err$ backwards from $t_1$ and forwards from $t_2$ preserves
the lower bounds on both moduli up to $\err$. Finally, at each switch,
\[
 \Psi_1-\Psi_0
   =\tfrac32\log\left|1+\frac{\Delta}{X\lambda_3}\right|=O_\eps(\delta).
 \qedhere
\]
\end{proof}

Use $\Psi_0$ on the outer intervals and $\Psi_1$ in the middle. The incoming
diagonal is $(\lambda,0,-\lambda)+O(\delta)$, and at $m'$ the order is reversed
up to $O(\delta)$ by Lemma~\ref{lem:three}. Thus the outer correction is
$O(\delta)$ at both midpoints. The total rescaled duration is $O(H_j)$, so
integrating \eqref{wdot} and adding both switch errors gives
\begin{equation}\label{eq:firstthree}
 Z(m')-Z_j=O(H_j\delta).
\end{equation}
The initial rising section $y_i$ lies in the first outer interval, where the
correction is bounded by Lemma~\ref{lem:switch}. Integrating only to $y_i$ and
using $Z(y_i)=u_i+\tfrac12\log\eps$ proves \eqref{secvalue}.

\subsection{The two wall contributions}

\begin{proof}[Completion of the proof of Lemma~\ref{drift}]
Consider each remaining wall from one long-stay midpoint to the next. For active
wall $a=w_\sigma$ and opposite wall $a_*=w_{-\sigma}$ put
\[
 \xi=\sigma p-1,\qquad \ell=(\xi^2+a^2)^{1/2},\qquad
 U=-\log a_*-f/2,\qquad V=U-\log a .
\]
The isolated passage estimates of Section~\ref{size} give $F,a_*=\err$.
Differentiating with \eqref{ode} yields
\begin{align*}
 \ell'&=F(\ell+\xi/\ell)+a_*^2\xi/\ell,\qquad
 \xi'=F(1+\xi)-a^2+a_*^2,\\
 U'&=(11-\ell^2+2\xi)/4+R_*,\\
 V'&=(11-\ell^2-2\xi)/4+R_*-F,\qquad
 R_*=-F/2+aa_*/2-a_*^2/4 .
\end{align*}
In particular $|\xi|\le\ell$ gives $\ell'=\err$. By \eqref{eq:fourmid} the
incoming radius is $L+O(\delta)$, where $L=3+c$ on the first wall and $L=1+c$ on
the second. This holds throughout each interval after integration.

To account for the large endpoint logarithms, put
$\tau=\operatorname{arsinh}(\xi/a)$. Since $a'/a=F+\xi$,
\[
 \tau'=\frac{\xi'-\xi a'/a}{\ell}=-\ell+\frac{F+a_*^2}{\ell}.
\]
Take $\nu=-1$ on the first wall and $\nu=1$ on the second. The two radii obey
$11-L^2=2\nu L$. Thus $\mathcal W=U+V+\nu\tau$ satisfies
\[
 \mathcal W'=(11-\ell^2)/2-\nu\ell+\err=O(\delta).
\]
At the endpoints $\xi_{\rm in}=L+O(\delta)$ and $\xi_{\rm out}=-L+O(\delta)$.
Use the first representation of $\tau$ at entry and the second at exit in the
identity
\[
 \tau=\log\frac{\ell+\xi}{a}=-\log\frac{\ell-\xi}{a}.
\]
The respective numerators are $2L+O(\delta)$, so
\[
 \tau_{\rm in}=\log(2L/a_{\rm in})+O(\delta),\qquad
 \tau_{\rm out}=-\log(2L/a_{\rm out})+O(\delta).
\]
With $C_L=\log(2L)$ and $V=U-\log a$, the endpoint values up to $O(\delta)$ are
\[
 \begin{array}{c|cc}
   &\mathcal W_{\rm in}&\mathcal W_{\rm out}\\ \hline
 \nu=-1 &2U_{\rm in}-C_L&2V_{\rm out}+C_L\\
 \nu=+1 &2V_{\rm in}+C_L&2U_{\rm out}-C_L
 \end{array}
\]
Each interval has length $O(H_j)$. Integrating $\mathcal W'$ and subtracting the
two columns gives
\begin{align*}
 V_{\rm out}^{(-)}-U_{\rm in}^{(-)}&=-\log[2(3+c)]+O(H_j\delta),\\
 U_{\rm out}^{(+)}-V_{\rm in}^{(+)}&=\phantom{-}\log[2(1+c)]+O(H_j\delta).
\end{align*}
At the common midpoint $V_{\rm out}^{(-)}=V_{\rm in}^{(+)}=u+v-f/2$. At the
initial midpoint $U_{\rm in}^{(-)}=Z(m')$, and at the final one reflection gives
$U_{\rm out}^{(+)}=v-f/2=Z_{j+1}$. Adding the two equations and using
\eqref{eq:firstthree} gives \eqref{lossstep}.
\end{proof}

\subsection{The cumulative error and the length of a run}

The factor $H_j$ in \eqref{lossstep} comes from integrating over a time of order
$H_j$. As $j$ approaches $N$, growth of this factor can overwhelm the decay of
$\theta^{N-j}$. We therefore estimate a fixed initial fraction of each run.

\begin{lemma}[Error on an initial fraction]\label{lem:partial}
Fix $0<\eta<1/2$. Put $J_*=\lfloor\eta N\rfloor$ and
$\Lambda=\theta^{1-2\eta}<1$. For all sufficiently large $s,N$,
\begin{equation}\label{eq:prefixerr}
 \sum_{j=0}^{J_*}H_j\delta_j\le C\bigl(H_0^{-1}+H_0\Lambda^N\bigr).
\end{equation}
In particular this bound, up to a constant factor, also holds for
$\sum_{j=0}^{J_*}|Z_{j+1}-Z_j+\chi|$.
\end{lemma}

\begin{proof}
For $j\le J_*$ we have $N-j\ge(1-\eta)N$, so Lemma~\ref{drift}
applies uniformly for large $s,N$. By \eqref{growth},
$H_j\ge(1+\kappa)^jH_0$. Using $te^{-\gamma t}\le2/(\gamma^2t)$ gives
\[
 \sum_{j=0}^{J_*}H_j e^{-\gamma H_j}
    \le \frac{2}{\gamma^2 H_0}\sum_{j\ge0}(1+\kappa)^{-j}
    =\frac{2(1+\kappa)}{\gamma^2\kappa H_0}.
\]
For the other contribution, \eqref{eq:pairedscale} gives
\[
 \sum_{j=0}^{J_*} H_j\theta^{N-j}
 \le C H_0\sum_{j=0}^{J_*}\theta^{N-2j}
 \le \frac{C H_0}{1-\theta^2}\theta^{N-2J_*}
 \le \frac{C H_0}{1-\theta^2}\Lambda^N .
\]
Adding proves \eqref{eq:prefixerr}, and \eqref{lossstep} proves the last assertion.
\end{proof}

\begin{proof}[Necessity in Theorem~\ref{main}]
Apply \eqref{secvalue} only at $j=0$ and $j=J_*$. At either section
$-\log\eps\le u_i\le 2H_j$. Using the upper bound at the first section and the
lower bound at the last, together with \eqref{eq:prefixerr}, yields
\[
 Z_0\le C(1+H_0),\qquad Z_{J_*}\ge-C(1+H_0).
\]
The $O(1)$ term of \eqref{secvalue} thus occurs only twice. Its
$O(H_j\delta_j)$ term is controlled by \eqref{eq:prefixerr} at both endpoints. Summing \eqref{lossstep} for $0\le j<J_*$ and using
Lemma~\ref{lem:partial} now gives
\[
 \chi J_*=Z_0-Z_{J_*}+O(H_0^{-1}+H_0\Lambda^N)\le C(1+H_0).
\]
Since $\eta N<J_*+1$ and $\chi>0$, Proposition~\ref{prop:time} implies
$N=O(H_0)=O(Q_s^2)$.

For a general alternating run of length $L$ starting at $s$, first remove the
part before the fixed late index required above. Trim at most one digit at each
end of the remainder to obtain whole pairs $12$. If their number is large, apply
the estimate just proved at the new start $s'$. The shift $s'-s$ is bounded
independently of the run, so $Q_{s'}\le3^{s'-s}Q_s$ by \eqref{den}. All
discarded digits and all runs with a bounded number of remaining pairs can be
included by increasing the same constant, since $Q_s\ge1$. This proves
\eqref{crit}.
\end{proof}

\begin{corollary}[Relative gain of the competing wall]\label{cor:gain}
Along runs of the same realization with $s,N\to\infty$ and $\log H_0=o(N)$, let
$G_j=e^{-Z_j}=w_+/\sqrt F$ at the prescribed midpoint in each incoming
orientation. For every fixed $0<\eta<1/2$ and
$J_*=\lfloor\eta N\rfloor$,
\[
 \sup_{0\le j<J_*}\left|\frac{G_{j+1}}{G_j}-e^\chi\right|\longrightarrow0,
 \qquad
 \sup_{0\le k\le J_*}\left|\frac{G_k}{G_0 e^{k\chi}}-1\right|\longrightarrow0,
\]
where
\[
 e^\chi=\frac{3+c}{1+c}
       =\frac{1+2\sqrt3}{2\sqrt3-1}
       =\frac{13+4\sqrt3}{11}\approx 1.8116548391 .
\]
\end{corollary}

\begin{proof}
We have $H_0\to\infty$ by Proposition~\ref{prop:time}, and
$\log(H_0\Lambda^N)=\log H_0+N\log\Lambda\to-\infty$.
The sum of the absolute errors in Lemma~\ref{lem:partial} therefore tends to
zero. It bounds each $|\log(G_{j+1}/G_j)-\chi|$ and each
$|\log(G_k/G_0)-k\chi|$ in the stated ranges. Exponentiation gives both conclusions.
\end{proof}

For example, in the realizable word of Proposition~\ref{prop:words}, formed from $(12)^{d_j}1$ with
$d_j=Q_{s_j}^2$ at their respective starting indices $s_j$, the displayed pairs
have $N=Q_{s_j}^2$ and $H_0\asymp Q_{s_j}^2$. Hence these runs satisfy the
hypothesis of Corollary~\ref{cor:gain}.
\section{Reconstruction of the vacuum spacetime}\label{vac}

We now pass from the flow of \eqref{ode} to a metric. Throughout this
section the labels of the two walls are fixed. In particular, no change
of coordinates is made when the orientation used in the block analysis
changes. Write $\mathcal N$ for the lapse in the time coordinate $y$.

\begin{proposition}[Vacuum reconstruction]\label{prop:vacuum}
Let $(p,F,w_+,w_-)$ be a bounded solution of \eqref{ode} on
$[0,\infty)$ with $F,w_+,w_->0$. For each $k\ne0$ the construction
below gives a smooth $T^2$-symmetric vacuum metric on
$(-\delta,\infty)\times\T^3$ for some $\delta>0$. In the chosen
integral basis the twist vector is $(0,k)^{\mathsf T}$ and the
orbit area density is $R=e^{-y}$. Every area slice is Cauchy.
The metric and the torus action determine $F$ and the unordered
pair $\{w_+,w_-\}$. For a separated realization they therefore
determine the entire word at the prescribed threshold.
\end{proposition}

\subsection{The metric in areal coordinates}

Local existence and uniqueness for \eqref{ode} extend the orbit
through $y=0$, with all three amplitudes still positive, to
$y>-\delta$ for some $\delta>0$~\cite{ODE}. Define
\begin{equation}\label{geom:change}
 \begin{aligned}
 R&=e^{-y}, & q&=2\sqrt{w_+w_-}, & \dd s&=-q\,\dd y,\\
 \rho&=\tfrac12\log(w_+/w_-), &
 e^{2\nu}&=2FR^2R_s^2/k^2, & s_*&=s(0).
 \end{aligned}
\end{equation}
The coordinate $s$ increases to the future. Put $C=\cosh\rho$ and
$S=\sinh\rho$. By \eqref{ode},
\[
 R_s=R/q,\qquad q'/q=F-1,\qquad (\log R_s)'=-F,\qquad
 \rho'=p,\qquad \nu'=-F/2-E/4.
\]
In particular $R_{ss}=FR/q^2$ and $R\rho_s=-R_s p$.
Using $w_+-w_-=qS$ and $w_+^2-w_-^2=q^2SC$ we find
\[
 (R\rho_s)_s=\frac{R_s}{q}(p'-Fp)=-RSC.
\]
Together with the equations for $R_s$ and $\nu'$ this gives
\begin{equation}\label{vacuum}
 \begin{aligned}
 (R\rho_s)_s&=-RSC, & R_{ss}&=\frac{k^2e^{2\nu}}{2R^3},\\
 2R_s\nu_s&=R_{ss}+\tfrac R2(\rho_s^2+S^2).
 \end{aligned}
\end{equation}

Let $x,z^1,z^2$ have period $2\pi$ and write $z=(z^1,z^2)^{\mathsf T}$.
Define the coefficients of the metric by
\begin{equation}\label{geom:fields}
 \begin{aligned}
 Y&=(C-S\cos x)^{-1}, & B&=b_0(s)-R\rho_s\cos x,\\
 (b_0)_s&=-RS^2, & N_s&=\frac{2R_{ss}}{k}(-B,1)^{\mathsf T},\\
 b_0(s_*)&=0, & N(s_*,x)&=0 .
 \end{aligned}
\end{equation}
All integrations are in $s$. Since $C>|S|$, all coefficients are
smooth and periodic in the spatial variables. Both $B$ and $N$ are
even in $x$. With $\omega=\dd z+N\,\dd x$ and
$2\phi=2\nu-\log Y$, set
\begin{equation}\label{geom:metric}
 g=e^{2\phi}(-\dd s^2+\dd x^2)
   +Y(\omega^1+B\omega^2)^2+R^2Y^{-1}(\omega^2)^2 .
\end{equation}
The translations generated by $V_A=\partial_{z^A}$ are isometries.
Their Gram matrix and the lapse are
\begin{equation}\label{geom:gram}
 G=\begin{pmatrix}Y&YB\\YB&YB^2+R^2/Y\end{pmatrix},
 \qquad \det G=R^2,\qquad
 \mathcal N=(-g^{-1}(\dd y,\dd y))^{-1/2}=qe^\phi .
\end{equation}
In the areal coordinates of \cite{BCIM,IW} the change from $s$ to
$R$ is regular since $R_s>0$. In the notation of \cite[Eq.~(1)]{IW},
with our periods, $e^{2U}=Y$, $A=B$, $(G,H)^{\mathsf T}=N$ and
$\alpha_{\rm IW}=R_s^{-2}$. For $\beta_{\rm IW}=\nu-\log R_s$,
the equations for the two shift coefficients in
\cite[Eqs.~(11)--(12)]{IW} give
$N_s=k e^{2\nu}R^{-3}(-B,1)^{\mathsf T}$, in agreement with
\eqref{vacuum} and \eqref{geom:fields}.

\subsection{The circle in the dual variables}

The choice of $Y$ and $B$ implements Moncrief's circular-loop
ansatz, recorded by Chru\'sciel~\cite{Ch91}. For the ordinary Gowdy
wave map, nontrivial circular loops give locally Bianchi
VII$_0$ metrics~\cite{Rendall}. Here we impose the circle on a
norm and its dual potential, as in the use of dual variables
in~\cite{BM}. This distinction matters for local homogeneity
in Section~\ref{rank}.

In the Ernst formulation of \cite[Eqs.~(3.7)--(3.11)]{Ch90},
take $c_1=0$ and an exact potential. Put $\Psi=YS\sin x$.
Then $e^{2u}=Y$ in that convention, and the scalar potential
denoted there by $\omega$ is $\pm\Psi$ up to an additive constant,
with the sign determined by orientation. The hyperbolic metric
$(\dd\Psi^2+\dd Y^2)/Y^2$ is four times the target metric of
that reference. Direct differentiation gives
\begin{align*}
 \Psi^2+(Y-C)^2&=S^2,\\
 Y^{-2}\Psi_s&=\rho_s\sin x,\qquad
 Y^{-2}\Psi_x=S(C\cos x-S).
\end{align*}
In the disk coordinate of \cite[Eq.~(32)]{Rendall},
\[
 \frac{\Psi+iY-i}{\Psi+iY+i}=\tanh(\rho/2)e^{-ix}.
\]
Thus the loop has hyperbolic radius $|\rho|$ and winds once when
$\rho\ne0$. The sign of $\rho$ keeps the parametrization smooth
through a collapse of the circle. By \eqref{vacuum},
\[
 B_x=R\rho_s\sin x=RY^{-2}\Psi_s,\qquad
 B_s=RS(C\cos x-S)=RY^{-2}\Psi_x.
\]
In particular the first equation has zero period in $x$, and
\eqref{geom:fields} provides a global periodic primitive with the
required $s$ derivative. In the twist-free normalization
$s=R=e^{-\tau}$ these two relations give the Gowdy-to-Ernst
transformation of \cite[Eq.~(7)]{RW} with
$(P_1,Q_1)=(-\log Y,\Psi)$ and $(P_2,Q_2)=(\tau+\log Y,B)$.

\subsection{Twist and recovery of the word}

We use the twist convention $RGe^{-2\phi}N_s$. Since
$G(-B,1)^{\mathsf T}=(0,R^2/Y)^{\mathsf T}$, the twist vector
is $(0,k)^{\mathsf T}$. To express this calculation intrinsically,
write $V_A^\flat=G_{AB}\omega^B$. In wedging $\dd V_A^\flat$
with both orbit covectors, every term containing $\omega^1$ or
$\omega^2$ drops out. Only $G_{AB}(N_s)^B\,\dd s\wedge\dd x$
contributes. In the orientation
$\dd s\wedge\dd x\wedge\dd z^1\wedge\dd z^2$ this gives
\[
 \star(V_1^\flat\wedge V_2^\flat\wedge\dd V_A^\flat)
       =-(RGe^{-2\phi}N_s)_A .
\]
The kernel of the resulting linear functional on the torus Lie
algebra is the line spanned by $V_1$. Its primitive integral
generator is therefore unique up to sign, so the action and the
metric determine $Y=g(V_1,V_1)$. A change of integral basis has
determinant $\pm1$ and leaves $R$ unchanged.

Let $\dd\ell=e^\phi\dd x$ be arclength on the quotient of an area
slice by the torus. Since the extrema of $Y$ are $e^{\pm|\rho|}$,
\begin{equation}\label{geom:read}
 \begin{aligned}
 q^{-1}&=\frac1{2\pi}\int_{\mathbb S^1}\mathcal N^{-1}\,\dd\ell,
 & F&=1+q'/q=\frac{k^2Y\mathcal N^2}{2R^4},\\
 \{w_+,w_-\}&=\tfrac q2\{\max_x Y,\min_x Y\}.
 \end{aligned}
\end{equation}
In particular the time-dependent amplitude $F$ is determined even
though the twist $k$ is constant. For a separated realization,
recover the rising twist times $y_i\ge0$ from $F=\eps$ with
$F>\eps$ immediately to the right. By \eqref{geom:read}, the
inequality in \eqref{wallcount} is just $\max(w_+,w_-)>\eps$.
On each wall passage it holds precisely in the interior. At each
endpoint every wall amplitude is at most $\eps$. Thus even two
wall passages sharing an endpoint give distinct components. There
are exactly $n_i$ components.

\subsection{The vacuum equations in an orthonormal frame}

We verify the vacuum equations directly. The same frame will
give both the expansion tensor and the curvature invariants in
Section~\ref{osc}. Introduce the coframe~\cite{ONeill}
\begin{equation}\label{geom:frame}
 \begin{aligned}
 \theta^0&=\mathcal N\,\dd y, & \theta^1&=e^\phi\dd x,\\
 \theta^2&=\sqrt Y(\omega^1+B\omega^2), &
 \theta^3&=R\omega^2/\sqrt Y .
 \end{aligned}
\end{equation}
Write $e_a$ for its dual frame and $D_a=\mathcal N e_a$. On
functions independent of $z$ these operators are
$(\partial_y,q\partial_x,0,0)$. In this section and the next set
\[
 d=w_+-w_-,\qquad r=w_++w_-,\qquad
 \zeta=\operatorname{sgn}(k)\sqrt{2F},
 \qquad t=Y(C\cos x-S),\qquad u=Y\sin x.
\]
The relations $r=qC$ and $d=qS$ imply
\begin{equation}\label{geom:circle}
 t^2+u^2=1,\qquad qY=r+d\,t.
\end{equation}

\begin{lemma}\label{lem:ricci}
For every positive solution of \eqref{ode}, the metric
\eqref{geom:metric} is Ricci flat on its domain of definition.
\end{lemma}

\begin{proof}
Put $a_0=\log Y$ and $\beta=Y^2/R^2$. Equation~\eqref{geom:fields}
and the formulas for $B_s,B_x$ give
\[
 (D_0a_0,D_1a_0)=(pt,-d\,u),\qquad
 \sqrt\beta(D_0B,D_1B)=(-d\,t,-pu).
\]
The derivatives of $N$ cancel in $\dd\omega^1+B\dd\omega^2$.
In $\mathcal N\dd\theta^3$ the corresponding coefficient of
$\theta^0\wedge\theta^1$ is
$-qR e^{-\nu}\partial_s N^2=-\zeta$, where $N^2$ denotes the
second component. Write $\theta^{ab}=\theta^a\wedge\theta^b$ and
$H=F/2+E/4+pt/2$. Differentiating \eqref{geom:frame} gives
\begin{equation}\label{forms}
\begin{aligned}
 \mathcal N\dd\theta^0&=-\tfrac12d\,u\,\theta^{01},\qquad \mathcal N\dd\theta^1=-H\,\theta^{01},\\
 \mathcal N\dd\theta^2&=\tfrac12 pt\,\theta^{02}-\tfrac12d\,u\,\theta^{12}-d\,t\,\theta^{03}-pu\,\theta^{13},\\
 \mathcal N\dd\theta^3&=-\zeta\,\theta^{01}-(1+pt/2)\theta^{03}+\tfrac12d\,u\,\theta^{13}.
\end{aligned}
\end{equation}

Define $C_{ab}{}^c=-\mathcal N\dd\theta^c(e_a,e_b)$ and
$\Gamma_{abc}=\mathcal N g(\nabla_{e_a}e_b,e_c)$, moving indices
with $\diag(-1,1,1,1)$. The Koszul formula~\cite{DG} becomes
$2\Gamma_{abc}=C_{abc}-C_{bca}+C_{cab}$.
The entries for $b<c$ are
\begin{equation}\label{geom:table}
\begin{array}{c|rrrrrr}
 a\backslash bc&01&02&03&12&13&23\\ \hline
 0&d\,u/2&0&0&0&\zeta/2&-d\,t/2\\
 1&-H&0&-\zeta/2&0&0&-pu/2\\
 2&0&pt/2&-d\,t/2&-d\,u/2&-pu/2&0\\
 3&-\zeta/2&-d\,t/2&-1-pt/2&-pu/2&d\,u/2&0
\end{array}
\end{equation}
Metric compatibility gives $\Gamma_{acb}=-\Gamma_{abc}$. For
the differentiation of $\mathcal N^{-1}\Gamma_{abc}$ we need
$\lambda_a=D_a\log\mathcal N$. The relevant rules follow from
\eqref{ode} and \eqref{geom:fields}. They are
\begin{equation}\label{geom:diff}
 \begin{aligned}
 \lambda&=(-1+F-H,d\,u/2,0,0),\\
 D_0(p,d,r)&=(Fp-dr,(F-1)d+pr,(F-1)r+pd),\\
 D_0\zeta&=\zeta(1+F/2-E/4),\qquad D_1(p,d,r,\zeta)=0,\\
 D_0(t,u)&=pu(-u,t),\qquad D_1(t,u)=(r+d\,t)(-u,t).
 \end{aligned}
\end{equation}
Use $\mathrm{Riem}(X,Y)=[\nabla_X,\nabla_Y]-\nabla_{[X,Y]}$
and set $\mathcal N^2\mathrm{Riem}(e_a,e_b)e_c=W_{abc}{}^h e_h$.
Since $\mathcal N[e_a,e_b]=C_{ab}{}^j e_j$, differentiation yields
\begin{equation}\label{curv}
 \begin{aligned}
 W_{abc}{}^h
   &=(D_a-\lambda_a)\Gamma_{bc}{}^h
         -(D_b-\lambda_b)\Gamma_{ac}{}^h\\
   &\quad+\Gamma_{bc}{}^j\Gamma_{aj}{}^h
        -\Gamma_{ac}{}^j\Gamma_{bj}{}^h-C_{ab}{}^j\Gamma_{jc}{}^h .
 \end{aligned}
\end{equation}
Substitution of \eqref{geom:table} and \eqref{geom:diff} with
$F=\zeta^2/2$ and $E=p^2+d^2$ cancels all mixed components in
the contraction. Before using \eqref{geom:circle} the result is
\[
 \mathcal N^2\Ric_{bc}=\sum_a W_{abc}{}^a
 =\tfrac12(1-t^2-u^2)\diag(p^2,d^2,0,0)_{bc}.
\]
Equation~\eqref{geom:circle} now gives $\Ric=0$.
\end{proof}

\subsection{Cauchy slices and proper time}

\begin{proof}[Proof of Proposition~\ref{prop:vacuum}]
The construction, Lemma~\ref{lem:ricci} and
the recovery of the word in \eqref{wallcount} leave only the Cauchy
property to prove. Write $g=-\mathcal N^2\dd y^2+g_y$, where
$g_y$ is the spatial metric. The covector $\dd y$ is timelike.
Along any time-oriented locally absolutely continuous causal curve,
$y$ is monotone and a lift $\mathbf x=(x,z^1,z^2)$ satisfies
\[
 |\dot{\mathbf x}|_{g_y}\le\mathcal N|\dot y|
 \quad\text{almost everywhere}.
\]
On a compact time slab the spatial metric has a uniform positive
lower bound relative to the flat torus metric and the lapse has
a finite upper bound. Integration along the lifted curve therefore
gives $|\Delta\mathbf x|\le C|\Delta y|$. The curve is a locally
Lipschitz graph over $y$, even if the original parametrization pauses.

Freeze the spatial norm at a point of this graph.
Continuity of $g_y$ and of the lapse bounds the norm of a nearby
increment by $(\mathcal N+o(1))|\Delta y|$, with $\mathcal N$
evaluated at the fixed point. Hence the graph satisfies the causal
inequality wherever it is differentiable. At either end of the
graph, a finite limit of $y$ interior to $(-\delta,\infty)$ gives
a limit of the spatial lift by the same Lipschitz bound. Appending
a vertical timelike segment there extends the curve. Thus a causal
curve inextendible in both directions in this spacetime ranges over
the full time interval and meets each area slice exactly once.
\end{proof}

\begin{lemma}\label{lem:lapse}
On the collapsing branch, $\mathcal N^2=O(R^3)$ uniformly in
space. Along any timelike curve tending to $R=0$ the remaining
proper time from area density $R$ is $O(R^{3/2})$.
\end{lemma}

\begin{proof}
Since $(\log(q/R))'=F>0$, there is a constant $c_1>0$ such that
$q\ge c_1R$ for $y\ge0$. Boundedness of the walls implies
\[
 Y^{-1}\le e^{|\rho|}=2\max(w_+,w_-)/q=O(R^{-1}).
\]
Now $\mathcal N^2=2FR^4/(k^2Y)$ by \eqref{geom:read}, and $F$
is bounded. The proper time is at most
$\int_y^\infty\max_x\mathcal N(\tilde y,x)\,\dd\tilde y
=O(e^{-3y/2})$.
\end{proof}

\subsection{The spatial curvature profile}

\begin{lemma}\label{lem:profile}
The scalar curvature $\,{}^{(3)}\mathcal R$ of an area slice satisfies
\begin{equation}\label{profile}
 -2\mathcal N^2\,{}^{(3)}\mathcal R=E\,u^2,\qquad
 \max_x u^2=1\quad\text{at}\quad \cos x=\tanh\rho .
\end{equation}
For a positive forward solution defined for all $y\ge0$, the
curvature vanishes on the two tori $x=0,\pi$ and is strictly
negative elsewhere.
\end{lemma}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=2.96cm,y=3.14cm,font=\small]
 \foreach \e in {0,0.5,1}{
  \draw[black!15] (0,\e)--(3.14159,\e);
  \node[left,inner sep=2pt] at (0,\e) {$\e$};}
 \foreach \u/\lab in {0/0,0.785398/{\pi/4},1.5708/{\pi/2},2.35619/{3\pi/4},3.14159/{\pi}}{
  \draw[black!18,densely dotted] (\u,0)--(\u,1);
  \node[below,inner sep=2pt] at (\u,0) {$\lab$};}
 \draw[black!75] (0,1.07)--(0,0)--(3.14159,0);
 \node at (3.27,-.08) {$x$};
 \node at (1.5708,1.28) {$-2\mathcal N^2\,{}^{(3)}\mathcal R/E$};
 \draw[twist,line width=1.25pt] plot[domain=0:180,samples=151,variable=\t]
  ({\t*pi/180},{(8*sin(\t)/(17-15*cos(\t)))^2});
 \draw[ink,line width=1pt,dash pattern=on 3pt off 1.3pt] plot[domain=0:180,samples=91,variable=\t]
  ({\t*pi/180},{sin(\t)^2});
 \draw[wall,line width=1.25pt] plot[domain=0:180,samples=151,variable=\t]
  ({\t*pi/180},{(8*sin(\t)/(17+15*cos(\t)))^2});
 \node[twist] at (.49,1.095) {$\rho=\log4$};
 \node[ink] at (1.5708,1.095) {$\rho=0$};
 \node[wall] at (2.65,1.095) {$\rho=-\log4$};
\end{tikzpicture}
\caption{The spatial profile in \eqref{profile} on half the quotient circle. The peak approaches $0$ or $\pi$ as one wall dominates. Between successive late walls $\rho$ crosses zero and the profile returns to $\sin^2 x$ (dashed).}
\label{fig:profile}
\end{figure}

\begin{proof}
Projecting the connection in \eqref{geom:table} onto the slice
gives its Levi-Civita connection~\cite{ONeill,DG}. Indeed, the
spatial brackets are tangential, so the projection is torsion
free and metric compatible. In \eqref{curv} restrict all indices,
including $j$, to $1,2,3$ and denote the result by $W^{(3)}$.
The two contributions to the scalar curvature are
\[
 W^{(3)}_{122}{}^1+W^{(3)}_{133}{}^1=-\tfrac12 E u^2,
 \qquad W^{(3)}_{233}{}^2=\tfrac14 E u^2 .
\]
Twice their sum is
$\mathcal N^2\,{}^{(3)}\mathcal R=-\tfrac12 E u^2$.
By \eqref{geom:circle} the maximum of $u^2$ occurs where $t=0$,
as shown in Figure~\ref{fig:profile}.

If $E(a)=0$, then $p(a)=0$ and $w_+(a)=w_-(a)$. Uniqueness
in \eqref{ode} preserves both equalities. Hence $F'=F(2+F)$ and
\[
 1+2/F(y)=(1+2/F(a))e^{-2(y-a)} .
\]
Positivity would require $y-a<\tfrac12\log(1+2/F(a))<1/F(a)$,
contradicting global forward existence. Thus $E>0$, and the zero
set follows from $u=Y\sin x$.
\end{proof}

Finally \eqref{geom:diff} gives $E'=2FE-2d^2$. Consequently
the maximum in \eqref{profile} increases on an isolated twist
with $p\ne0$ and decreases on an isolated wall, in the sense of
the limiting amplitude $E$ on the boundary of the state space.
\section{Oscillation and local spatial inhomogeneity}\label{osc}

The word records a property of entire area slices. We first
establish an oscillation that can be detected along any single
causal curve approaching $R=0$. We then use spacetime invariants
to rule out local spatial homogeneity independently of the
choice of slices.

\subsection{Expansion of the area slices}

Let $n=\mathcal N^{-1}\partial_y$ be the unit normal towards
collapse. Write $K=\tfrac12\mathcal L_n g_y$ for the second
fundamental form and $P^i{}_j=K^i{}_j/\tr K$ for the normalized
expansion tensor. Its eigenvalues are the generalized Kasner
exponents~\cite{R97,BIW}. We use the fixed labels and frame of
Section~\ref{vac}.

\begin{lemma}\label{lem:expansion}
In the spatial frame of \eqref{geom:frame}, let
$D=-\mathcal N\tr K$. Then
\begin{equation}\label{DP}
 \begin{aligned}
 D&=1+F/2+E/4+pt/2,\\
 DP&=\begin{pmatrix}
 D-1&0&\zeta/2\\
 0&-pt/2&d\,t/2\\
 \zeta/2&d\,t/2&1+pt/2
 \end{pmatrix}.
 \end{aligned}
\end{equation}
In particular $D\ge3/4$, $|\tr K|\to\infty$ uniformly as $R\to0$,
and
\begin{equation}\label{constraint}
 1-\tr(P^2)=\frac{E(1-t^2)}{2D^2}
           =\frac{E(Y\sin x)^2}{2D^2}.
\end{equation}
\end{lemma}

\begin{proof}
Write $\eta_i$ for the restriction of $\theta^{i+1}$ to a slice,
$i=0,1,2$. At fixed spatial coordinates \eqref{forms} gives
\begin{align*}
 \eta_0'&=-(F/2+E/4+pt/2)\eta_0,\\
 \eta_1'&=(pt/2)\eta_1-d\,t\,\eta_2,\\
 \eta_2'&=-(1+pt/2)\eta_2-\zeta\eta_0 .
\end{align*}
The shift in $y$ vanishes, so $\mathcal N K$ is the symmetric part
of the coefficient matrix in these equations. Taking its negative
gives $DP$ and taking the trace gives $D$. Completing the square,
as in the areal mean-curvature estimate of~\cite{ARW}, gives
\[
 D=1-\tfrac14t^2+\tfrac14(p+t)^2+\tfrac14d^2+\tfrac12F\ge\tfrac34 .
\]
The divergence follows from Lemma~\ref{lem:lapse}. Squaring the
matrix in \eqref{DP} yields
$D^2-\tr((DP)^2)=E(1-t^2)/2$, which proves \eqref{constraint}.
\end{proof}

For $k>0$ this matrix specializes the orthonormal-frame formula
of~\cite[Eqs.~(B2)--(B5)]{BIW} (Eqs.~(112)--(115) in the preprint).
The corresponding variables there satisfy
\[
 w=1+pt,\qquad e^{P_{\rm BIW}}\partial_\tau Q_{\rm BIW}=-d\,t,
 \qquad -\partial_\tau\mu/2=2F,\qquad
 \partial_\tau\lambda=2F-E-2pt-1.
\]
Using $\zeta$ in \eqref{DP} retains the sign of $k$.

\subsection{Limits along causal curves}

\begin{proposition}\label{prop:osc}
For a separated realization, the ordered triple of eigenvalues of
$P$ has no limit along any time-oriented, locally absolutely continuous causal
curve approaching $R=0$.
\end{proposition}

\begin{proof}
First, the factor $E/(2D^2)$ in \eqref{constraint} stays between
two positive constants on a sufficiently late tail. Indeed $D$ is
bounded above by boundedness of the solution and below by
Lemma~\ref{lem:expansion}. On each stay $|p|\ge b-1/20$.
On a passage $E'=2FE-2d^2\ge-2E$, and the passage durations are
uniformly bounded since the reference speeds range over compact
sets and the threshold is fixed. Integration from the start of
each late passage gives the asserted lower bound for $E$.

Next, a causal curve has a limiting quotient angle. For
$y_i\le y<y_{i+1}$, \eqref{accum} gives
$0\le J(y)\le J(y_{i+1})=O(i+1)$. By \eqref{den},
$Q_{i+2}\ge2Q_i$, so \eqref{hsize} and \eqref{clock} give
$y\ge y_i\gtrsim 2^i$ for large $i$. Thus $J(y)=o(y)$ and
\[
 q(y)=q(y_0)\exp\big(J(y)-y+y_0\big)
\]
is integrable. Using the graph parametrization from the proof
of Proposition~\ref{prop:vacuum}, discard the two nonnegative
orbit terms in \eqref{geom:metric}. This gives
$|\dd x/\dd y|\le q$ almost everywhere. In particular $x$ has
a limit $x_\infty$ on the quotient circle.

In fixed labels the walls alternate in sign by the block rule
of Section~\ref{sec:problem}. At their rising crossings the active
wall equals $\eps$ and the other tends to zero by passage convergence.
Consequently $\rho=\tfrac12\log(w_+/w_-)$ tends to opposite
infinities on the two subsequences and vanishes at some time
between each pair of successive late wall entries.

\smallhead{The case $\sin x_\infty\ne0$}
Along the wall entries, $Y^{-1}=\cosh\rho\,(1-\cos x\tanh\rho)$
tends to infinity, since the second factor stays bounded away
from zero. At the intervening zeros of $\rho$ we have $Y=1$.
Thus the right side of \eqref{constraint} tends to zero on the
first sequence and stays bounded away from zero on the second.
This precludes convergence of $\tr(P^2)$.

\smallhead{The case $\cos x_\infty=\delta\in\{-1,1\}$}
Suppose the ordered spectrum converges. At the entries of walls
of sign $-\delta$ we have $\tanh\rho\to-\delta$, so
\[
 t=\frac{\cos x-\tanh\rho}{1-\cos x\tanh\rho}\longrightarrow\delta .
\]
By \eqref{constraint} the only possible limit of $\tr(P^2)$ is
one. The lower bound for $E/(2D^2)$ now forces $|t|\to1$ on the
entire tail. By continuity $t$ eventually has a fixed sign, hence
$t\to\delta$.

Consider instead the walls of sign $\delta$. Choose a subsequence
on which the incoming reference speeds converge. Align each
passage at its rising crossing. The isolated crossing states
depend continuously on the speeds by \eqref{integrals}, and the
limiting crossing is transverse. Continuous dependence and the
duration condition therefore give a common open interval of
positive phases on which the actual states converge to a wall with
$w_\delta>0$ and $F=w_{-\delta}=0$. At every such phase the limit
of $t$ along the curve is the same number $\delta$.

On this limiting wall, \eqref{DP} gives one eigenvalue
$(D-1)/D$. The two others have sum $1/D$ and product
$-(D-1)/D^2$ by $\tr P=\tr(P^2)=1$. Thus
\[
 \det P=-\frac{(D-1)^2}{D^3},\qquad
 D'=\tfrac14 E'+\tfrac{\delta}2p'=-w_\delta^2<0 .
\]
Here the derivative is taken on the limiting wall, where $t$ is
constant, $E'=-2w_\delta^2$ and $p'=-\delta w_\delta^2$.
The derivative of $-(D-1)^2/D^3$ with respect to $D$ equals
$(D-1)(D-3)/D^4$. Since $D$ strictly decreases, the determinant
takes distinct values at two fixed phases of the limiting wall.
Along the chosen subsequence both phases correspond to times
tending to infinity. Convergence of the ordered spectrum would
give the same limiting determinant at both phases, a contradiction.
\end{proof}

\subsection{A curvature test for local spatial homogeneity}\label{rank}

The nonconstant scalar curvature in \eqref{profile} refers to a
particular foliation. To exclude a transitive action on spacelike
hypersurfaces of any foliation, we use the full spacetime curvature.
Set $\mathsf R_{abcd}=\mathcal N^{-2}W_{abcd}$, with the last
index lowered by the frame metric. Choose the alternating tensor
so that $\epsilon^{0123}=1$ in \eqref{geom:frame} and define
\begin{equation}\label{geom:invariants}
 \mathcal I=\tfrac18\mathsf R_{abcd}\mathsf R^{abcd},\qquad
 \mathcal J=-\tfrac1{32}\epsilon^{abij}\mathsf R_{abch}
                                      \mathsf R_{ij}{}^{ch}.
\end{equation}

\begin{proposition}\label{prop:rank}
For every separated realization,
$\dd\mathcal I\wedge\dd\mathcal J\ne0$ on a dense open subset
of $y>0$. In particular no nonempty open subset of this region
is locally spatially homogeneous.
\end{proposition}

We first find points of rank two using the stays before positive
walls. The extension to a dense open set will use only the
differentiation rules of Section~\ref{vac}.

\begin{lemma}\label{lem:axisrank}
There are arbitrarily late points with $x=0$ at which
$\partial_y\mathcal I\,\partial_x\mathcal J\ne0$ and
$\partial_y\mathcal J=0$.
\end{lemma}

\begin{proof}
Every other wall is positive in the fixed labels. On the stay
before each positive wall the prescribed velocity is at least
$27/10$, hence $p\ge5/2$. With the rate gap $\mu=1/25$ of
Section~\ref{sec:problem}, each amplitude on a stay of length $T$
is at most $\eps e^{-\mu T/2}$ at its midpoint. This follows by
integrating its logarithmic rate from the appropriate endpoint.
As the stay lengths tend to infinity, boundedness gives a
subsequence of midpoints with
\[
 (p,d,r,\zeta)\longrightarrow(P_*,0,0,0),\qquad P_*>2 .
\]
At $x=0$ one has $(t,u)=(1,0)$ for every member of this subsequence.

Write $I_*=\mathcal N^4\mathcal I$ and
$J_*=\mathcal N^4\mathcal J$. By \eqref{geom:table}--\eqref{curv}
these are polynomials in $(p,d,r,\zeta,t,u)$. We may therefore
evaluate them at the limiting state even though the limiting
amplitudes lie on the boundary. To compute them, introduce the
electric and magnetic parts of the scaled vacuum
curvature~\cite{CCBR,Costa},
\[
 A_{ij}=W_{0i0j},\qquad M_{ij}=W_{kl0j},
 \qquad (i,k,l)\ \text{cyclic in }(1,2,3).
\]
The dual on the first pair satisfies $(\star W)_{0i0j}=-M_{ij}$
in our orientation, so
$\mathcal J=-(\star\mathsf R)_{abcd}\mathsf R^{abcd}/16$.
The spatial Ricci equations give $W_{klmn}=-A_{ij}$ when
$(j,m,n)$ is also cyclic. Thus in the ordered pairs
$01,02,03,23,31,12$ the curvature array has blocks
$A,M^{\mathsf T},M,-A$, and the two contractions reduce to
\[
 I_*=\sum_{i,j=1}^3(A_{ij}^2-M_{ij}^2),\qquad
 J_*=\sum_{i,j=1}^3 A_{ij}M_{ij}.
\]

The reflection $(x,z)\mapsto(-x,-z)$ preserves the metric
because $B$ and $N$ in \eqref{geom:fields} are even in $x$.
It fixes the temporal frame vector and reverses the three spatial
ones. Each $W_{kl0j}$ changes sign under this reflection. The
components are independent of $z$, so $M=0$ at $x=0$ for every
$y$. In particular $\mathcal J=\partial_y\mathcal J=0$ there.

Near $x=0$ use $u$ as the angular coordinate at fixed $y$.
Here $t=\sqrt{1-u^2}$ and $\partial_u t=0$ at $u=0$. Substituting
$d=r=\zeta=0$ in \eqref{curv} and retaining the constant term of
$A$ and the linear term of $M$ in $u$ gives
\[
\begin{aligned}
 8A&=\diag(-4p-2p^2,\ 4p+4p^2+p^3,\ -2p^2-p^3),\\
 8\partial_u M&=\diag(-4p-4p^2,\ 4p+8p^2+p^3,\ -4p^2-p^3).
\end{aligned}
\]
Since $M=0$ at $u=0$, only the derivative of $M$ contributes to
$\partial_u J_*$ there. Contraction at $p=P_*$ gives
\[
 I_*=\frac{p^2(p+2)^2(p^2+2p+4)}{32}>0,\qquad
 \partial_u J_*=\frac{p^2(p+1)(p+2)^2(p+4)}{32}>0 .
\]
All the $D_0$ derivatives of $(p,d,r,\zeta,t,u)$ vanish at the
limiting point by \eqref{geom:diff}, so $D_0 I_*=0$ there.
Along the chosen subsequence at $x=0$ use
$\mathcal N^4\partial_y\mathcal I=D_0 I_*-4\lambda_0 I_*$
and $\partial_x u=Y$. Since $J_*=0$ there, differentiating
the lapse factor contributes nothing to $\partial_x\mathcal J$.
We obtain
\[
 \begin{aligned}
 \mathcal N^4\partial_y\mathcal I
   &\longrightarrow (4+P_*^2+2P_*)I_*\big|_{\rm lim}>0,\\
 \frac{\mathcal N^4}{Y}\partial_x\mathcal J
   &\longrightarrow \partial_u J_*\big|_{\rm lim}>0 .
 \end{aligned}
\]
Both scaling factors are positive at each selected point, which
proves the assertion.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:rank}]
On the connected cylinder $(0,\infty)\times\mathbb S^1$ consider
the real algebra of functions
\[
 \mathcal A=\R[p,d,r,\zeta,t,u,\mathcal N^{-1}].
\]
It is a quotient of a polynomial ring in finitely many variables
and hence Noetherian by the Hilbert basis theorem~\cite{HB}.
The rules \eqref{geom:diff}, together with
$D_a\mathcal N^{-1}=-\lambda_a\mathcal N^{-1}$ and $F=\zeta^2/2$,
show that $\mathcal A$ is stable under $D_0$ and $D_1$. In
particular it contains $\mathcal I,\mathcal J$ and the function
\[
 \mathcal H=(D_0\mathcal I)(D_1\mathcal J)
              -(D_1\mathcal I)(D_0\mathcal J).
\]
This is $q$ times the Jacobian in $(y,x)$, and $q>0$.

Suppose $\mathcal H$ vanishes on a nonempty open patch. The
ideal in $\mathcal A$ of functions vanishing there is stable under
both derivatives, as in polynomial differential invariant
arguments~\cite{GP}. Choose a finite generating column $v$ for
this ideal. Stability gives matrices $M_a$ with entries in
$\mathcal A$ such that $D_a v=M_a v$ for $a=0,1$. Take a point
of the patch. At its fixed time the equation
$\partial_x v=q^{-1}M_1v$ propagates $v=0$ around the circle
by uniqueness for linear systems~\cite{ODE}. At every angle the
equation $\partial_y v=M_0v$ then gives $v=0$ throughout the time
interval. Thus $\mathcal H$ would vanish everywhere, contrary to
Lemma~\ref{lem:axisrank}. Its nonzero set is open by continuity
and dense by the preceding argument. The same holds on the
spacetime after taking the product with the symmetry tori.

Every local isometry preserves the curvature tensor and hence
$\mathcal I$ and $|\mathcal J|$~\cite{Lake,PS}. The absolute value
allows for orientation reversal. By continuity $\mathcal J$ itself
is constant on each connected component of an isometry orbit.
If an open region were locally spatially homogeneous, a
three-dimensional spacelike orbit would pass through a point of
rank two in that region~\cite{SMF}. Its tangent space would lie in
$\ker\dd\mathcal I\cap\ker\dd\mathcal J$, which has dimension two.
This proves the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{geometric}]
Proposition~\ref{prop:vacuum} gives the reconstructed vacuum
spacetime, its Cauchy slices and the recovery of its word.
Lemmas~\ref{lem:lapse}, \ref{lem:profile} and~\ref{lem:expansion}
give the proper-time, curvature and mean-curvature assertions.
Proposition~\ref{prop:osc} proves nonconvergence of the ordered
spectrum along each causal curve in question, and
Proposition~\ref{prop:rank} excludes local spatial homogeneity.
\end{proof}
\smallhead{Formalization}
The accompanying Lean~4.34.1~\cite{Lean} sources, using Mathlib~\cite{Mathlib},
include proofs of both directions of the selection criterion
\eqref{crit}, the asymptotic twist count in Proposition~\ref{prop:time},
and the uniform midpoint gain on some fixed positive initial fraction
of a run. The extension to every fixed fraction $0<\eta<1/2$ in
Corollary~\ref{cor:gain} follows here from \eqref{eq:pairedscale}.

\par\bigskip
\phantomsection
\pdfbookmark[1]{Acknowledgments}{acknowledgments}
{\centering\large\scshape Acknowledgments\par}
\medskip
The authors were partially supported by the National Natural Science
Foundation of China (NSFC, Grant No.~12571234) and by the Fundamental
Research Funds for the Central Universities of HUST (Grant
No.~2025BRSXA001).

\par\bigskip
\phantomsection
\pdfbookmark[1]{Use of AI}{use-of-ai}
{\centering\large\scshape Use of AI\par}
\medskip
We conducted this research through a series of exchanges with Codex
(OpenAI). Codex played a major role in analyzing the two source
manuscripts, exploring mathematical ideas, formulating the results,
developing the proofs, and writing and running the programs used to check
the calculations. It also helped us search the literature and verify
bibliographic details. Most of this paper, including a substantial part of
the mathematical arguments, was drafted with its assistance.

We will not submit this paper until we have checked the proofs and
computations and fully understand every part of the manuscript, including
the hypotheses and conclusions of each theorem. We may then rewrite the
paper in our own words. We take full responsibility for the entire work.
\phantomsection
\addcontentsline{toc}{section}{References}
\begingroup
\fontsize{9.3}{10.9}\selectfont

\endgroup
\end{document}